\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[margin=1in]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage[english]{babel}
\usepackage{array,tabularx,ragged2e}
\usepackage{mathtools}
\usepackage{caption}
\usepackage{xurl}
\usepackage{graphicx}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,backgrounds,matrix,decorations.pathreplacing,patterns}
\newcolumntype{L}[1]{>{\RaggedRight\arraybackslash}p{#1}}
\newcolumntype{Y}{>{\RaggedRight\arraybackslash}X}
\AtBeginDocument{\lefthyphenmin=3\righthyphenmin=3}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The exceptional group F4(3) as a complex hyperbolic braid quotient},pdfauthor={Syrinx Achatini}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\title{The exceptional group $F_4(3)$ as a complex hyperbolic braid quotient}
\author{Syrinx Achatini}
\date{12 December 2026}
\begin{document}
\maketitle

\begin{abstract}
Imposing $\mu^3=1$ on each mirror meridian $\mu$ gives the exceptional simple group $F_4(3)$ for the Gaussian Fano $7$-ball and the trivial group for the Barnes--Wall $9$-ball. We prove that the fourteen Fano meridians generate the $7$-ball braid group. The period spaces of eight points on a line and of plane quartics supply the Curtis--Tits relations. A marked family of K3 double planes gives a $26$-dimensional representation over $\mathbb F_3$ which descends to the full braid group. The spherical relation for eight points lifts to an involution in the $7$-ball quotient. In the $9$-ball it rotates two normal blocks simultaneously, forcing the quotient to collapse.
\end{abstract}

\section{Introduction}\label{sec:intro}

Meridian quotients of reflection-arrangement braid groups impose finite relations $\mu^k=1$ on positive orbifold meridians. Classical examples include Coxeter's quotients $B_n/\langle\!\langle\sigma^p\rangle\!\rangle$ \cite{Coxeter1959} and mapping class groups modulo powers of Dehn twists \cite{Humphries1992,BanerjeeHuxford2024}, yielding finite reflection and symplectic groups.

Over the Eisenstein integers $\mathbb Z[\omega]$, norm-$3$ roots give order-$3$ reflections (\emph{triflections}), and the natural quotient sets $\mu^2=1$. Examples include the cubic-threefold ball \cite{ACT2011} and Allcock's rank-$14$ lattice $3L_4\perp H$ \cite{Allcock2009}. Allcock--Basak \cite{AllcockBasak2025} narrowed its quadratic quotient to the Bimonster $(\mathbb M\times\mathbb M)\rtimes C_2$ or $C_2$.

A striking feature of Allcock's $13$-ball lattice is that its reflection group is generated by $26$ standard roots whose incidence graph is that of the projective plane $\mathbb{P}^2(\mathbb{F}_3)$ ($13$ points and $13$ lines)~\cite{Basak2007}. More generally, two reflections with the same multiplier $\zeta_m=e^{2\pi i/m}$, in roots $r_1,r_2$ with distinct mirrors satisfy the braid relation $R_1 R_2 R_1 = R_2 R_1 R_2$ precisely when
\[
\frac{|h(r_1,r_2)|^2}{h(r_1,r_1)\,h(r_2,r_2)} = \frac{1}{|1 - \zeta_m|^2} = \frac{1}{4\sin^2(\pi/m)}.
\]
For the crystallographic orders $m \in \{2,3,4\}$, the denominator $q = |1 - \zeta_m|^2$ takes the values $q = 4, 3, 2$, respectively. Forming the Gram matrix of the $2(q^2+q+1)$ points and lines of $\mathbb{P}^2(\mathbb{F}_q)$ with normalized incident pairing $-1/\sqrt{q}$ yields, modulo its $(q^2+q)$-dimensional radical, a hyperbolic space of signature $(q^2+q+1, 1)$:
\begin{enumerate}
\item for $m=2$, $q=4$ (real reflections over $\mathbb Z$, $\mathbb P^2(\mathbb F_4)$), real mirrors separate contractible chambers; the real complement modulo its reflection group has trivial orbifold fundamental group;
\item for $m = 3$, $q = 3$ (Eisenstein triflections over $\mathbb{Z}[\omega]$, $\mathbb{P}^2(\mathbb{F}_3)$), one obtains Allcock's $13$-ball with $\mu^2 = 1$;
\item for $m = 4$, $q = 2$ (Gaussian tetraflections over $\mathcal{G} = \mathbb{Z}[i]$, the Fano plane $\mathbb{P}^2(\mathbb{F}_2)$), one obtains a complex hyperbolic $7$-ball over $\mathcal{G}$ with natural cubic meridian quotient $\mu^3 = 1$.
\end{enumerate}

The Fano $7$-ball gives the exceptional simple group $F_4(3)$. Adjoining one rank-$2$ block gives Basak's Barnes--Wall $9$-ball \cite{Basak2020}, whose cubic quotient is trivial. The distinction lies in the $D_4^{\mathcal G}$ normal center: its quarter-turn survives as an involution in the $7$-ball quotient, while the additional block forces it to vanish.

\medskip

Throughout the paper, set $\mathcal{G} = \mathbb{Z}[i]$ and $\pi = 1+i$, with Hermitian forms conjugate-linear in the first variable. Let
\[
D = D_4^{\mathcal{G}} = \{(z_1,z_2) \in \mathcal{G}^2 : z_1 + z_2 \equiv 0 \pmod{\pi}\}
\]
with $h(z,w) = \bar{z}_1 w_1 + \bar{z}_2 w_2$, and let $H_\pi$ be the hyperbolic plane with Gram matrix $\begin{pmatrix} 0 & \bar{\pi} \\ \pi & 0 \end{pmatrix}$ in an ordered basis $(f,e)$, so $h(e,f)=\pi$. Taking orthogonal sums yields the nested $\pi$-modular Hermitian lattices
\[
L_5 = 2D \perp H_\pi \;\subset\; L_7 = 3D \perp H_\pi \;\subset\; L_9 = 4D \perp H_\pi
\]
of signatures $(5,1)$, $(7,1)$, and $(9,1)$. Here $\mathbb{B}(L_5)$ is Kond\=o's period domain for $8$ unordered points on $\mathbb{P}^1$ \cite{Kondo2005}; retaining its normal tube gives $\operatorname{Sp}_6(3)$ modulo cubes, as shown below. The orthogonal complement $3D \perp [-2]$ of a single root in $L_7$ has a $6$-ball as its period domain. Deleting the nodal and hyperelliptic mirrors and taking the projective arithmetic quotient gives the moduli space of smooth plane quartics \cite{Kondo2000, HeckmanRieken2016}.

For $j \in \{5,7,9\}$, let $\mathbb{B}(L_j) \subset \mathbb{P}(L_j \otimes_{\mathcal{G}} \mathbb{C})$ be the complex hyperbolic $j$-ball of negative lines, $\mathcal{H}_j \subset \mathbb{B}(L_j)$ the union of the orthogonal mirrors $r^\perp \cap \mathbb{B}(L_j)$ of all norm-$2$ roots $r \in L_j$, and $\Gamma_j = P\operatorname{Refl}(L_j) \subset \mathrm{PU}(L_j)$ the projective group generated by the order-$4$ reflections (\emph{tetraflections})
\[
R_r(v) = v - (1-i)\frac{h(r,v)}{h(r,r)}\,r \qquad (h(r,r) = 2).
\]
Define the complex hyperbolic braid group and its cubic meridian quotient by
\[
G_j = \pi_1^{\mathrm{orb}}\bigl((\mathbb{B}(L_j) \setminus \mathcal{H}_j)/\Gamma_j\bigr),
\qquad
Q_j = G_j / \langle\!\langle \mu^3 : \mu \text{ a positively oriented orbifold meridian} \rangle\!\rangle.
\]
A positively oriented orbifold meridian $\mu$ maps to a tetraflection of order $4$ in $\Gamma_j$, so $\mu^4$ is a full topological loop encircling the mirror; imposing $\mu^3 = 1$ replaces the local order-$4$ mirror ramification by order $3$.

On $L_7$, fix $14$ norm-$2$ roots indexed by the seven points $x, x_1, x_2, x_3, b_1, b_2, b_3$ and seven lines $n, a_1, a_2, a_3, c_1, c_2, c_3$ of the Fano plane, with incidences $(b_i,n)$, $(b_i,a_i)$, $(b_i,c_i)$, $(x,a_i)$, $(x_i,a_i)$, and $(x_i,c_j)$ ($i \neq j$). Roots on the same side and non-incident pairs are orthogonal; incident pairs $(p,\ell)$ satisfy $h(p,\ell) = -\pi$. Rescaling line roots by $\bar{\pi}/\sqrt{2}$ makes all incident pairings equal to $-\sqrt{2}$, and the sum of the $14$ rescaled roots spans a symmetric basepoint $\tau \in \mathbb{B}(L_7) \setminus \mathcal{H}_7$. Each root $v$ defines a standard positively oriented meridian $r_v \in G_7$ along the shortest geodesic segment from $\tau$ to $v^\perp$. Every incident pair $(p,\ell)$ spans a copy of $D_4^{\mathcal{G}}$ with local reflection group $\mathrm{ST}_8$ (number eight in the Shephard--Todd list) and braid group $B_3$, so $r_p r_\ell r_p = r_\ell r_p r_\ell$ and $(r_p r_\ell)^3$ has order dividing $2$ in $Q_7$.

Figure~\ref{fig:gaussian-mirror-graphs} compares the Fano marking with the compressed Barnes--Wall diagram.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line width=.42pt,draw=black,every node/.style={font=\small,text=black}]
\draw[] (1.42293,1.13475) -- (0.00000,-1.82000);
\draw[] (1.42293,1.13475) -- (0.78967,1.63976);
\draw[] (1.42293,1.13475) -- (1.77437,0.40499);
\draw[] (0.00000,1.82000) -- (0.78967,1.63976);
\draw[] (-1.77437,-0.40499) -- (0.78967,1.63976);
\draw[] (-1.77437,-0.40499) -- (-1.77437,0.40499);
\draw[] (-1.77437,-0.40499) -- (-1.42293,-1.13475);
\draw[] (0.78967,-1.63976) -- (0.00000,-1.82000);
\draw[] (0.78967,-1.63976) -- (1.42293,-1.13475);
\draw[] (0.78967,-1.63976) -- (-1.77437,0.40499);
\draw[] (0.00000,1.82000) -- (1.42293,-1.13475);
\draw[] (1.77437,-0.40499) -- (1.42293,-1.13475);
\draw[] (1.77437,-0.40499) -- (1.77437,0.40499);
\draw[] (1.77437,-0.40499) -- (-1.42293,-1.13475);
\draw[] (-0.78967,-1.63976) -- (0.00000,-1.82000);
\draw[] (-0.78967,-1.63976) -- (-0.78967,1.63976);
\draw[] (-0.78967,-1.63976) -- (-1.42293,-1.13475);
\draw[] (0.00000,1.82000) -- (-0.78967,1.63976);
\draw[] (-1.42293,1.13475) -- (-0.78967,1.63976);
\draw[] (-1.42293,1.13475) -- (1.77437,0.40499);
\draw[] (-1.42293,1.13475) -- (-1.77437,0.40499);
\draw[fill=gray!62] (0.00000,1.82000) circle[radius=.085cm];
\node[anchor=south,inner sep=.3pt] at (0.00000,2.00000) {$x$};
\draw[fill=white] (0.78967,1.63976) circle[radius=.085cm];
\node[anchor=west,inner sep=.3pt] at (0.86777,1.80194) {$a_{1}$};
\draw[fill=gray!62] (1.42293,1.13475) circle[radius=.085cm];
\node[anchor=west,inner sep=.3pt] at (1.56366,1.24698) {$b_{1}$};
\draw[fill=white] (1.77437,0.40499) circle[radius=.085cm];
\node[anchor=west,inner sep=.3pt] at (1.94986,0.44504) {$c_{1}$};
\draw[fill=gray!62] (1.77437,-0.40499) circle[radius=.085cm];
\node[anchor=west,inner sep=.3pt] at (1.94986,-0.44504) {$x_{2}$};
\draw[fill=white] (1.42293,-1.13475) circle[radius=.085cm];
\node[anchor=west,inner sep=.3pt] at (1.56366,-1.24698) {$a_{2}$};
\draw[fill=gray!62] (0.78967,-1.63976) circle[radius=.085cm];
\node[anchor=west,inner sep=.3pt] at (0.86777,-1.80194) {$b_{2}$};
\draw[fill=white] (0.00000,-1.82000) circle[radius=.085cm];
\node[anchor=north,inner sep=.3pt] at (0.00000,-2.00000) {$n$};
\draw[fill=gray!62] (-0.78967,-1.63976) circle[radius=.085cm];
\node[anchor=east,inner sep=.3pt] at (-0.86777,-1.80194) {$b_{3}$};
\draw[fill=white] (-1.42293,-1.13475) circle[radius=.085cm];
\node[anchor=east,inner sep=.3pt] at (-1.56366,-1.24698) {$c_{3}$};
\draw[fill=gray!62] (-1.77437,-0.40499) circle[radius=.085cm];
\node[anchor=east,inner sep=.3pt] at (-1.94986,-0.44504) {$x_{1}$};
\draw[fill=white] (-1.77437,0.40499) circle[radius=.085cm];
\node[anchor=east,inner sep=.3pt] at (-1.94986,0.44504) {$c_{2}$};
\draw[fill=gray!62] (-1.42293,1.13475) circle[radius=.085cm];
\node[anchor=east,inner sep=.3pt] at (-1.56366,1.24698) {$x_{3}$};
\draw[fill=white] (-0.78967,1.63976) circle[radius=.085cm];
\node[anchor=east,inner sep=.3pt] at (-0.86777,1.80194) {$a_{3}$};
\draw[] (6.69015,2.22206) -- (5.89961,1.89461);
\draw[] (6.71005,2.17402) -- (5.91950,1.84657);
\draw[] (6.72995,2.12598) -- (5.93940,1.79852);
\draw[] (6.74985,2.07794) -- (5.95930,1.75048);
\draw[] (5.89961,1.89461) -- (5.95930,1.75048);
\draw[] (5.92945,1.82255) -- (5.19972,1.52028);
\draw[] (6.69015,2.07794) -- (7.48070,1.75048);
\draw[] (6.71005,2.12598) -- (7.50060,1.79852);
\draw[] (6.72995,2.17402) -- (7.52050,1.84657);
\draw[] (6.74985,2.22206) -- (7.54039,1.89461);
\draw[] (7.48070,1.75048) -- (7.54039,1.89461);
\draw[] (7.51055,1.82255) -- (8.24028,1.52028);
\draw[] (6.74985,-2.07794) -- (5.95930,-1.75048);
\draw[] (6.72995,-2.12598) -- (5.93940,-1.79852);
\draw[] (6.71005,-2.17402) -- (5.91950,-1.84657);
\draw[] (6.69015,-2.22206) -- (5.89961,-1.89461);
\draw[] (5.95930,-1.75048) -- (5.89961,-1.89461);
\draw[] (5.92945,-1.82255) -- (5.19972,-1.52028);
\draw[] (6.74985,-2.22206) -- (7.54039,-1.89461);
\draw[] (6.72995,-2.17402) -- (7.52050,-1.84657);
\draw[] (6.71005,-2.12598) -- (7.50060,-1.79852);
\draw[] (6.69015,-2.07794) -- (7.48070,-1.75048);
\draw[] (7.54039,-1.89461) -- (7.48070,-1.75048);
\draw[] (7.51055,-1.82255) -- (8.24028,-1.52028);
\draw[] (5.19972,1.52028) -- (8.87000,0.00000);
\draw[] (8.24028,1.52028) -- (4.57000,0.00000);
\draw[] (5.19972,-1.52028) -- (8.87000,0.00000);
\draw[] (8.24028,-1.52028) -- (4.57000,0.00000);
\draw[] (5.16092,1.53635) -- (4.53120,0.01607);
\draw[] (5.19972,1.52028) -- (4.57000,0.00000);
\draw[] (5.23852,1.50421) -- (4.60880,-0.01607);
\draw[] (8.20148,1.50421) -- (8.83120,-0.01607);
\draw[] (8.24028,1.52028) -- (8.87000,0.00000);
\draw[] (8.27908,1.53635) -- (8.90880,0.01607);
\draw[] (5.23852,-1.50421) -- (4.60880,0.01607);
\draw[] (5.19972,-1.52028) -- (4.57000,0.00000);
\draw[] (5.16092,-1.53635) -- (4.53120,-0.01607);
\draw[] (8.27908,-1.53635) -- (8.90880,-0.01607);
\draw[] (8.24028,-1.52028) -- (8.87000,0.00000);
\draw[] (8.20148,-1.50421) -- (8.83120,0.01607);
\draw[] (6.75323,0.03323) -- (6.05391,0.73256) -- (5.86582,0.78772) -- (5.16649,1.48705);
\draw[] (6.68677,-0.03323) -- (5.98744,0.66609) -- (5.93228,0.85418) -- (5.23295,1.55351);
\draw[] (5.95986,0.76014) -- (5.19972,1.52028);
\draw[] (6.75323,-0.03323) -- (7.45256,0.66609) -- (7.50772,0.85418) -- (8.20705,1.55351);
\draw[] (6.68677,0.03323) -- (7.38609,0.73256) -- (7.57418,0.78772) -- (8.27351,1.48705);
\draw[] (7.48014,0.76014) -- (8.24028,1.52028);
\draw[] (6.68677,0.03323) -- (5.92663,-0.72691) -- (5.99309,-0.79337) -- (5.23295,-1.55351);
\draw[] (6.75323,-0.03323) -- (5.99309,-0.79337) -- (5.92663,-0.72691) -- (5.16649,-1.48705);
\draw[] (5.95986,-0.76014) -- (5.19972,-1.52028);
\draw[] (6.68677,-0.03323) -- (7.44691,-0.79337) -- (7.51337,-0.72691) -- (8.27351,-1.48705);
\draw[] (6.75323,0.03323) -- (7.51337,-0.72691) -- (7.44691,-0.79337) -- (8.20705,-1.55351);
\draw[] (7.48014,-0.76014) -- (8.24028,-1.52028);
\draw[dash pattern=on 2.8pt off 2.8pt] (8.24028,1.52028) to[out=207,in=63] (5.19972,-1.52028);
\draw[dash pattern=on 2.8pt off 2.8pt] (6.72000,2.15000) to[out=252,in=108] (6.72000,-2.15000);
\draw[dash pattern=on 2.8pt off 2.8pt] (5.19972,1.52028) to[out=297,in=153] (8.24028,-1.52028);
\draw[dash pattern=on 2.8pt off 2.8pt] (4.57000,0.00000) to[out=342,in=198] (8.87000,-0.00000);
\draw[dash pattern=on 2.8pt off 2.8pt] (6.72000,0) to[out=30,in=90] (7.63000,0) to[out=-90,in=-30] (6.72000,0);
\draw[fill=gray!62] (6.72000,2.15000) circle[radius=.145cm];
\node[anchor=south,inner sep=0pt] at (6.72000,2.39000) {$a$};
\draw[fill=gray!62] (6.72000,-2.15000) circle[radius=.145cm];
\node[anchor=north,inner sep=0pt] at (6.72000,-2.39000) {$z$};
\draw[fill=white] (5.19972,1.52028) circle[radius=.145cm];
\node[anchor=south east,inner sep=0pt] at (5.02972,1.70028) {$b_i$};
\draw[fill=white] (8.24028,1.52028) circle[radius=.145cm];
\node[anchor=south west,inner sep=0pt] at (8.41028,1.70028) {$h_i$};
\draw[fill=gray!62] (4.57000,0.00000) circle[radius=.145cm];
\node[anchor=east,inner sep=0pt] at (4.33000,0.00000) {$g_i$};
\draw[fill=gray!62] (8.87000,0.00000) circle[radius=.145cm];
\node[anchor=west,inner sep=0pt] at (9.11000,0.00000) {$c_i$};
\draw[fill=white] (5.19972,-1.52028) circle[radius=.145cm];
\node[anchor=north east,inner sep=0pt] at (5.02972,-1.70028) {$d_i$};
\draw[fill=white] (8.24028,-1.52028) circle[radius=.145cm];
\node[anchor=north west,inner sep=0pt] at (8.41028,-1.70028) {$f_i$};
\draw[fill=gray!62] (6.72000,0.00000) circle[radius=.145cm];
\node[anchor=west,inner sep=0pt] at (6.94000,0.00000) {$e_{ij}$};
\end{tikzpicture}
\caption{The Gaussian Fano marking of $L_7$ (left) and the compressed Barnes--Wall diagram (right), redrawn after \cite[Fig.~1 and \S5.1]{Basak2020}. Labels are independent between panels. On the right, $a,z$ are singletons; each $b_i,c_i,d_i,f_i,g_i,h_i$ represents four vertices, and $e_{ij}$ represents six ($1\leq i<j\leq4$). Bundles encode indexed families, not Coxeter edge multiplicities: singleton bundles join all four indices, while single and triple strokes between four-vertex families mean equal and unequal indices. The centre bundles join $e_{ij}$ to $d_k,f_k$ for $k\in\{i,j\}$ and to $b_k,h_k$ for $k\notin\{i,j\}$. Dashed family arcs pair equal indices (also $a$ with $z$); the dashed self-loop joins complementary $e$-pairs. Each expanded solid or dashed edge has braid length $3$ or $4$, respectively; unjoined vertices commute.}
\label{fig:gaussian-mirror-graphs}
\end{figure}

\filbreak
\begin{theorem}\label{thm:Q7}
The cubic meridian quotient of the Gaussian $7$-ball braid group is isomorphic to the finite exceptional simple group $F_4(3)$:
\[
Q_7 \cong F_4(3).
\]
Moreover, the $14$ standard Fano meridians $r_v$ generate $G_7$. With the Fano marking furnished by the Curtis--Tits construction below, every local central element $(r_p r_\ell)^3$ for an incident pair $(p,\ell)$ is a nontrivial involution in $F_4(3)$.
\end{theorem}

\begin{theorem}\label{thm:Q9}
For the Gaussian Barnes--Wall lattice $L_9 = 4D \perp H_\pi$ in $\mathrm{PU}(9,1)$, the cubic meridian quotient is trivial:
\[
Q_9 = 1.
\]
\end{theorem}

\subsection{Structure of the proofs}\label{subsec:org}

Choose a point of the Fano plane and a line through it. The eight vertices orthogonal to both form a chordless octagon (Figure~\ref{fig:fano-octagon}). Its meridians are the circular half twists of eight points on $\mathbb P^1$. Their spherical relation measures a rotation in the normal block spanned by the chosen pair.

Section~\ref{sec:upper} compares these octagons with the plane-quartic tubes of single mirrors. The Hodge class and the Johnson homomorphism give the additional relations needed to identify the group generated by the fourteen meridians in any nontrivial cubic quotient. Height reduction at a cusp shows that they generate $G_7$ itself.

To prove nontriviality, Section~\ref{sec:lower} passes to an index-$4$ overlattice $T$ of $L_7$. For fixed $T$ the K3 model gives fifteen markings, one for each pairing of six Weierstrass points. For fixed $L_7$ there are $1{,}071$ choices of $T$. Local braid groups separate the permutation of these choices from the action on the Chevalley module.

Section~\ref{sec:Q9} uses the upper bound in a normal tube in the $9$-ball. Section~\ref{sec:outlook} compares the two lifts of the spherical relation and considers the intermediate $8$-ball.

Appendix~\ref{app:comp} links the finite calculations to the Gaussian part of \emph{Complex Hyperbolic Ball Quotients} (CHBQ) at \url{https://github.com/SyrinxQwQ/CHBQ}.

\section{Upper bound for the Gaussian \texorpdfstring{$7$}{7}-ball: \texorpdfstring{$Q_7 \in \{1, F_4(3)\}$}{Q7 ∈ \{1, F4(3)\}}}\label{sec:upper}

Throughout Sections~\ref{sec:upper} and~\ref{sec:lower}, write $L = L_7 = 3D \perp H_\pi$ and $\Gamma = \Gamma_7 = P\operatorname{Refl}(L)$.
We first identify the local subgroups carried by the Fano meridians, and then prove that these meridians generate $G_7$ as a group. The initial arithmetic argument gives the reflection-group generation and normal generation needed along the way.

\subsection{Arithmetic generation and normal \texorpdfstring{$5$}{5}-ball tubes}\label{subsec:upper-lattice}

\subsubsection{Arithmetic generation and normal generation}\label{subsubsec:arith-gen}

\begin{proposition}\label{prop:arith-gen}
All norm-$2$ roots of $L$ form a single $\operatorname{Refl}(L)$-orbit, and $\Gamma$ is generated by the $14$ Fano tetraflections. Consequently, $G_7$ is normally generated by mirror meridians, all positively oriented meridians are conjugate in $G_7$, and $Q_7$ is normally generated by any single positively oriented meridian.
\end{proposition}

\begin{proof}
Fix a Fano line root $n$ and a point $x\notin n$. For each $p\in n$, let $a_p$ be the line through $p,x$ and let $c_p$ be the third line through $p$. The three expressions $e=\pi p+a_p+c_p$ give the same null vector. Since $h(e,x)=-\bar\pi$ and $h(e,n)=-2$, the vector $f=-ix-e$ satisfies $h(e,f)=\pi$. The projections of the three path blocks $\{a_p,p,c_p\}$ into $H_\pi^\perp$ are mutually orthogonal copies of $D_4^{\mathcal G}$. In each block the roots have coordinates $(\pi,0;1)$, $(-1,-1;0)$, and $(0,\pi;0)$. Together their tetraflections generate the horizontal translations $N=3D_4^{\mathcal G}$ and the linear group $\mathrm{ST}_8^3$. The fourth power of the product in any block is the primitive vertical translation $f\mapsto f+i\pi e$. Conjugating the cusp roots and the first-shell representative $x$ by this subgroup gives all height-$0$ and first-shell roots, where the shell of $r$ is $|m|^2$ with $h(e,r)=\pi m$.

On the second shell ($|m|^2 = 2$), roots with one nonzero component mod $\pi N$ lie at squared horizontal distance $1$ from $N$ and are reduced by a first-shell reflection. The root $n$ has all three components nonzero mod $\pi$, and $\mathrm{ST}_8^3$ acts transitively on such triples; fixing the horizontal center $(1,0)^3$, swapping coordinates and translating by $(1,-1)$ in one block shifts the vertical coordinate by $1/\bar{\pi} - 1 = i\pi/2$, merging both vertical cosets into one orbit. For $|m|^2 \ge 3$, Basak's height-reduction criterion \cite[Lemma~3.6, \S5.3]{Basak2020} applies: if the squared distance to $N$ is at most $2$, a first-shell reflection reduces height; otherwise, in each $D_4$ Voronoi $24$-cell centered at the nearest lattice point, convexity yields a unit-norm deep-hole vertex $v$ with $d_{\mathrm{hole}}^2 = \|z - v\|^2 \le 1 - \|z\|^2$, giving a triple-hole second-shell center at total squared distance $< 1$ and strictly reducing height.

Thus every norm-$2$ root lies in the orbit of the $14$ Fano roots. Since incident roots satisfy $R_p R_\ell R_p = R_\ell R_p R_\ell$ and the Heawood graph is connected, all roots form one $\operatorname{Refl}(L)$-orbit and $\Gamma$ is generated by the $14$ tetraflections. Because $\mathbb{B}(L)$ is contractible, $\pi_1(\mathbb{B}(L)\setminus\mathcal{H}_7)$ is normally generated by full loops $\mu^4$, giving normal generation of $G_7$ and $Q_7$.
\end{proof}

\subsubsection{Normal lift of the \texorpdfstring{$8$}{8}-point spherical word and \texorpdfstring{$\operatorname{Sp}_6(3) \circ \operatorname{SL}_2(3)$}{Sp6(3) ∘ SL2(3)}}\label{subsubsec:sp6-sl2}

The $5$-ball tube links an eight-point braid group to the local braid group of an incident Fano pair. We begin with the cubic quotient of the latter.

\begin{lemma}\label{lem:local-sl23}
In $\langle a, b \mid a^3 = b^3 = 1,\; aba = bab \rangle$, the central element $z = (ab)^3 = (aba)^2$ satisfies $z^2 = 1$, and the group is isomorphic to $\operatorname{SL}_2(3)$ with center $\langle z \rangle \cong C_2$.
\end{lemma}

\begin{proof}
Direct expansion gives $(ab^{-1})^2 = (ab^2)(ab^2) = ab(bab)b = ab(aba)b = (ab)^3 = z$ and $a(ab^{-1})a^{-1} = (aba)^{-1}$; squaring the latter yields $z = z^{-1}$, so $z^2 = 1$. The matrices $\begin{pmatrix}1&1\\0&1\end{pmatrix}$ and $\begin{pmatrix}1&0\\-1&1\end{pmatrix}$ generate $\operatorname{SL}_2(3)$ of order $24$ with $(AB)^3 = -I$, while the quotient by $\langle z \rangle$ is $A_4$ of order $12$.
\end{proof}

Pick an incident Fano pair $(p,\ell)$ spanning $D \cong D_4^{\mathcal{G}}$, splitting $L = D \perp K$ with $K \cong L_5$ (unique up to isometry \cite[Lemma~4.1]{Basak2020}). No mixed norm-$2$ root meets $\mathbb{B}(K)$, so a thin punctured normal tube around $\mathbb{B}(K)$ sees only the six normal mirrors of $D$ (with local braid group $B_3$ and positive normal quarter-turn $c = (r_p r_\ell)^3$) and the tangential mirrors of $K$.

\begin{proposition}\label{prop:sp6-sl2}
Let $F : B_8 \to G_7$ use the dual frame of $dx/y$ and a fixed normal vector, extending across each adjacent collision disk, with spherical relation $\eta_j$ ($\exp = 14$) and full affine twist $Z_8$ ($\exp = 56$). Then
\[
F(\eta_j) = c, \qquad F(Z_8) = c^4.
\]
In particular, $Q_7^{\mathrm{ab}} = 1$. Moreover, if $Q_7 \neq 1$, the normal--tangential tube embeds the central product
\[
\operatorname{Sp}_6(3) \circ \operatorname{SL}_2(3) = \bigl(\operatorname{Sp}_6(3) \times \operatorname{SL}_2(3)\bigr)/\langle(-I,-I)\rangle \le Q_7,
\]
with common central involution $c = (r_p r_\ell)^3 \neq 1$.
\end{proposition}

\begin{proof}
On $y^4 = \prod_{j=1}^8 (x - z_j)$, looping $z_8$ positively around the other seven points ($s = 1/z_8$ circling $0$ clockwise) scales $\omega = dx/y = s^{1/4} dx/Y$ by $-i$ and therefore rotates the dual normal bundle $\operatorname{Hom}(\ell, D_{\mathbb{C}})$ by $+i$, giving $F(\eta_j) = c$; similarly scaling $x \mapsto ax$, $y \mapsto a^2 y$ scales $\omega$ by $a^{-1}$ and gives $F(Z_8) = c^4$. Abelianizing in $Q_7$ gives $14t=6t$ and $3t=0$, hence $t=0$.

Write $\bar F:B_8\to Q_7$ for the composite. Lemma~\ref{lem:local-sl23} gives $c^2=1$, hence $\bar F(Z_8)=1$. To reduce to $B_7=\langle\sigma_1,\ldots,\sigma_6\rangle$, use the two end spherical words
\[
\eta_8=\sigma_7\cdots\sigma_2\sigma_1^2\sigma_2\cdots\sigma_7,
\qquad
\eta_1=\sigma_1\cdots\sigma_6\sigma_7^2\sigma_6\cdots\sigma_1.
\]
The identity $Z_8=Z_7\eta_8$ gives $\bar F(Z_7)=c^{-1}=c$. Removing the seven-strand factors from $\bar F(\eta_1)=c$ puts $\bar F(\sigma_7^2)$ in $\bar F(B_7)$. Since $\sigma_7=(\sigma_7^2)^2$ modulo cubes, $\bar F(B_8)=\bar F(B_7)$.

The closed double cover branched at eight points gives $\rho:B_8\to\operatorname{Sp}_6(3)$, with $\rho(\eta_j)=-I$ and $\rho(Z_8)=I$ by the corresponding square-root scaling. On $B_7$, its kernel is normally generated by cubes of half-twists and double twists around $3$- and $5$-point disks \cite[Corollary~B]{BanerjeeHuxford2024}. The first two vanish under $\bar F$ by the cubic relations and $z^2=1$. Complementary $5$- and $3$-point boundary lifts differ by a power of $c$, so their squares agree. Thus $\bar F(B_7)$ is a quotient of $\operatorname{Sp}_6(3)$. The same end-word calculation determines the seventh generator in both images, proving compatibility on $B_8$, with $-I$ mapping to $c$.

If $Q_7\ne1$, meridians are nontrivial, so the symplectic quotient loses at most its center. An adjacent product cubed represents $(-I_2)\oplus I_4$, which survives and is another $D_4^{\mathcal G}$ normal quarter-turn. Such blocks split integrally and have isometric $\pi$-modular complements of signature $(5,1)$ \cite[Lemma~4.1]{Basak2020}; hence they are conjugate under $\mathrm U(L)$, which normalizes $\Gamma$. Thus $c\ne1$. Both factors now embed: every nontrivial normal subgroup of $\operatorname{SL}_2(3)$ contains $-I$. Since they commute, their intersection is precisely the common center.
\end{proof}

\subsubsection{Cusp blocks and octagon basepaths}\label{subsubsec:cusp-octagon}

The cusp blocks and orthogonal octagons identify the preceding tube groups with standard meridians at $\tau$. Figure~\ref{fig:fano-octagon} shows a normal edge and its octagon.

\begin{figure}[!htbp]
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,draw=black,text=black,line cap=round,line join=round]
\draw[black,line width=.9pt] (5.85000,0.00000) -- (5.38137,1.13137);
\draw[black,line width=.9pt] (5.85000,0.00000) -- (5.38137,-1.13137);
\draw[black,line width=.9pt] (4.25000,1.60000) -- (5.38137,1.13137);
\draw[black,line width=.35pt] (2.65000,-0.00000) -- (3.11863,1.13137);
\draw[black,line width=.9pt] (2.65000,-0.00000) -- (3.11863,-1.13137);
\draw[black,line width=.35pt] (4.25000,1.60000) -- (3.11863,1.13137);
\draw[black,line width=.55pt] (-0.62000,0.00000) -- (0.62000,0.00000);
\draw[black,line width=.9pt] (4.25000,-1.60000) -- (5.38137,-1.13137);
\draw[black,line width=.9pt] (4.25000,-1.60000) -- (3.11863,-1.13137);
\node[circle,draw=black,fill=black!55,line width=.4pt,minimum size=5.2pt,inner sep=0pt,label={[font=\small,inner sep=1.5pt]below:$b_{3}$}] (b3) at (-0.62000,0.00000) {};
\node[circle,draw=black,fill=white,line width=.4pt,minimum size=5.2pt,inner sep=0pt,label={[font=\small,inner sep=1.5pt]below:$c_{3}$}] (c3) at (0.62000,0.00000) {};
\node[circle,draw=black,fill=black!55,line width=.4pt,minimum size=5.2pt,inner sep=0pt,label={[font=\small,inner sep=1.5pt]above:$x$}] (x) at (4.25000,1.60000) {};
\node[circle,draw=black,fill=white,line width=.4pt,minimum size=5.2pt,inner sep=0pt,label={[font=\small,inner sep=1.5pt]above right:$a_{1}$}] (a1) at (5.38137,1.13137) {};
\node[circle,draw=black,fill=black!55,line width=.4pt,minimum size=5.2pt,inner sep=0pt,label={[font=\small,inner sep=1.5pt]right:$b_{1}$}] (b1) at (5.85000,0.00000) {};
\node[circle,draw=black,fill=white,line width=.4pt,minimum size=5.2pt,inner sep=0pt,label={[font=\small,inner sep=1.5pt]below right:$c_{1}$}] (c1) at (5.38137,-1.13137) {};
\node[circle,draw=black,fill=black!55,line width=.4pt,minimum size=5.2pt,inner sep=0pt,label={[font=\small,inner sep=1.5pt]below:$x_{3}$}] (x3) at (4.25000,-1.60000) {};
\node[circle,draw=black,fill=white,line width=.4pt,minimum size=5.2pt,inner sep=0pt,label={[font=\small,inner sep=1.5pt]below left:$c_{2}$}] (c2) at (3.11863,-1.13137) {};
\node[circle,draw=black,fill=black!55,line width=.4pt,minimum size=5.2pt,inner sep=0pt,label={[font=\small,inner sep=1.5pt]left:$b_{2}$}] (b2) at (2.65000,-0.00000) {};
\node[circle,draw=black,fill=white,line width=.4pt,minimum size=5.2pt,inner sep=0pt,label={[font=\small,inner sep=1.5pt]above left:$a_{2}$}] (a2) at (3.11863,1.13137) {};
\node at (1.70,0) {$\perp$};
\node at (0,-.72) {$D$};
\node at (4.25,-2.23) {$D^\perp\cong L_5$};
\end{tikzpicture}
\caption{The induced Fano subgraph on the normal edge $(b_3,c_3)$ and its eight perpendicular roots; the four roots $n,a_3,x_1,x_2$ are omitted. The absence of edges between the two components expresses orthogonality, and the octagon has no chords. Its six heavier edges join the seven consecutive roots $x,a_1,b_1,c_1,x_3,c_2,b_2$, the $A_7$ chain for $B_8$; the two thin edges close the octagon. The octagon and normal edge yield the two factors of $H_D=\operatorname{Sp}_6(3)\circ\operatorname{SL}_2(3)$. Gray and open vertices are the Fano point and line classes.}
\label{fig:fano-octagon}
\end{figure}

\begin{proposition}\label{prop:cusp-octagon-sym}
\begin{enumerate}
\item \looseness=1
For each Fano line $n$ (resp.\ point $p$), the three orthogonal $D_4^{\mathcal{G}}$ blocks through the cusp $e_n$ (resp.\ $e_p$) yield three triples of standard meridians based at $\tau$ satisfying $B_4$ relations and sharing the same $4$-strand full twist $u_n$ (resp.\ $u_p$), equal to the primitive vertical cusp loop.
\item For any incident Fano edge $(p,\ell)$ with $D = \mathcal{G}p + \mathcal{G}\ell$, the eight standard meridians of the chordless octagon orthogonal to $D$, based at $\tau$, are the based images of the circular half twists of an $8$-point configuration. They satisfy the $B_8$ relations in $G_7$ and the symplectic quotient relations in $Q_7$ described in Proposition~\ref{prop:sp6-sl2}.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) At $\tau$, the normalized height $-h(v,v)/|h(e_n,v)|^2$ is $t_\tau=7/(6+5\sqrt2)>1/2$. Each block has horizontal coordinate $y_\tau=(-i/\sqrt2,i(1-1/\sqrt2))$, at squared distance $2-\sqrt2$ from $D$. Mirrors in higher shells have height at most $1/2$. If two blocks remain fixed at $y_\tau$, first-shell intersections have height at most $\sqrt2-1<t_\tau$. We may therefore transport each block toward the cusp without crossing any additional mirror.

In the real plane $y=(-iu,iv)$ the three walls are $u=1$, $u=v$, and $v=0$. They bound the mirror-free triangle $0<v<u<1$ containing $y_\tau$, with angles $\pi/4,\pi/4,\pi/2$. The parabolic period model for four weights $1/4$ has total weight $1$, collision weight $1/2$, and a nonzero flat Hermitian form, so \cite[Theorem~5.13]{CHL2005} applies. Its chamber of ordered real points develops to this triangle. Take the three paths to the adjacent collision faces in the ordered real chamber. Passing to the unordered configuration turns the corresponding exchanges into positive half twists. The single chamber fixes their three tails at once.

The full twist rotates the four points together. Its projection to configurations modulo translation and dilation is constant, so its horizontal braid is trivial. Above a regular horizontal point the high part of the cusp has contractible fiber. Dividing by the primitive vertical translation makes this fiber homotopy equivalent to a circle. Thus each full twist lies in the cyclic image of the vertical fiber, and its arithmetic endpoint determines the exponent. By Proposition~\ref{prop:arith-gen} that endpoint in each block is $f\mapsto f+i\pi e$. This gives the same positive primitive loop in all three blocks. Duality gives the point-cusp statement.

(2) Write $\tau=t+s\in K_{\mathbb C}\oplus D_{\mathbb C}$, with $a=3\sqrt2-2$, $-t^2=40\sqrt2-8$, and $s^2=-t^2-14a$. In the chamber of eight cyclically ordered real points, consecutive vanishing cycles have adjacent pairing of modulus $\sqrt2$ and are otherwise orthogonal. Choose their phases according to the Fano point and line classes. Six consecutive cycles then identify with a basis of $K$, and their pairings determine the remaining two. The negative line fixed by cyclic rotation is $[t]$. The geodesic paths from this symmetric point to the adjacent collision faces give all eight circular half twists with a common basepoint.

The octagon roots are exactly the roots with $|h(t,r)|\le a$, and every nonzero null vector $z\in K$ satisfies $|h(t,z)|>36/5$. These bounds separate the tangential footpaths from all other mirrors. To transport them back to $\tau$, we also exclude mixed mirrors.

For an octagon root $r$, let $P_r$ be orthogonal projection onto $\mathbb Cr$, set $t_r(v)=t-vP_rt$, and consider $z(v,w)=t_r(v)+ws$, where $0\le v\le1$ and $0<w\le1$. This rectangle compares the tangential path at $t$ with the standard path at $\tau$. If a mixed mirror $j^\perp$, with $j=j_K+j_D$, meets it, then
\[
|h(j_K,t_r(v))|=w|h(j_D,s)|\le\sqrt{m s^2},
\qquad m=h(j_D,j_D).
\]
Since $-t_r(v)^2\ge-t^2$, for $m\ge4$ reverse Cauchy--Schwarz instead gives
\[
|h(j_K,t_r(v))|^2\ge(m-2)(-t^2)>m s^2.
\]
For $m=2$, $j_K$ is nonzero null. Decomposing it along $t$ and $t^\perp$, with $d=a^2/(2(-t^2))$, gives
\[
|h(j_K,t_r(v))|\ge\bigl(1+d-\sqrt{d(1+d)}\bigr)|h(j_K,t)|
>0.817(36/5)>\sqrt{2s^2}.
\]
Both cases contradict the intersection bound. Transport through this mirror-free rectangle, using the frame of Proposition~\ref{prop:sp6-sl2}, identifies all eight circular half twists with the standard octagon meridians at $\tau$.
\end{proof}

\subsection{The Kond\=o \texorpdfstring{$6$}{6}-ball tube and the mod-\texorpdfstring{$3$}{3} Hodge--Johnson extension}\label{subsec:upper-6ball}

The tube normal to a single mirror supplies further root groups through the moduli space of plane quartics.

\subsubsection{Walls, Humphries' quotient \texorpdfstring{$D_3$}{D3}, and the four-line degeneration}\label{subsubsec:6ball-D3}

Fix a Fano line root $a\in L$. Its complement $K=a^\perp\cap L\cong3D_4^{\mathcal G}\perp[-2]$ is Kond\=o's $6$-ball lattice for plane quartics \cite{Kondo2000}. For a norm-$2$ root $s\in K$, the saturation of $\mathcal Ga\perp\mathcal Gs$ in $L$ distinguishes the two kinds of wall. At a \emph{nodal} wall the sum is primitive. At a \emph{hyperelliptic} wall it has index two in a copy of $D_4^{\mathcal G}$.

The period group of the quartics is $\mathrm{PU}(K)$ \cite[Theorem~5.3]{HeckmanRieken2016}. It is generated by nodal monodromies, since the parameter space is a projective discriminant complement with irreducible discriminant and $\operatorname{PGL}_3(\mathbb C)$ is connected. Each of these monodromies lifts to a tetraflection fixing $a$. The kernel of restriction from the stabilizer of $\mathbb Ca$ in $\mathrm{PU}(L)$ is generated by $R_a$, since after multiplication by a common unit its elements act identically on $K$. Thus $\Gamma$ contains the whole line stabilizer, and transitivity in Proposition~\ref{prop:arith-gen} gives $\Gamma=\mathrm{PU}(L)$.

Write $\widetilde C$ for the orbifold group of the punctured normal tube over the quartic locus and $C(a)$ for its image in $Q_7$. Along a hyperelliptic wall let $r_a,b$ be the two standard meridians of the local $B_3$. The central braid $z=(r_ab)^3$ rotates the normal block. Removing the rotation in the $a$-direction gives $\eta=zr_a^{-1}$, with $\eta^2=r_a$ in $Q_7$. Let $C_{\rm tub}$ be the quotient of $\widetilde C$ by this relation and the cubes of the normal and nodal meridians. Killing $\langle r_a\rangle$ restores smooth hyperelliptic curves with order-$2$ inertia. Thus $C_{\rm tub}/\langle r_a\rangle$ is a quotient of $D_3=\operatorname{Mod}_3/\langle\!\langle T_{\rm ns}^3\rangle\!\rangle$. Humphries' proof \cite[proof of Theorem~2]{Humphries1992} gives its $14$-dimensional symplectic kernel $W=\Lambda^3H/(\Omega\wedge H)$, where $H=H_1(\Sigma_3,\mathbb F_3)$. Consequently $|C_{\rm tub}|\le3^{15}|\operatorname{Sp}_6(3)|$.

In the orthogonal frame $(v_L,\ell_1,\ldots,\ell_7)$, where $v_L=e_n+n$, the point $\tau$ has coordinates $(1,-s,\ldots,-s)$ with $s=(3-\sqrt2)/7$. Dropping the $a$-coordinate projects it into $\mathbb B(K)$ near the four-line point $[v_L]$, whose dual graph is $K_4$. Along the geodesic transport quadrilateral to each of the ten roots non-incident to $a$, we have $\|z\|^2<1/2$. An additional mirror meeting it would satisfy $|r_0|^2\le\|z\|^2/(1-\|z\|^2)<1$. The value $r_0=0$ gives only the orthogonal axes. The remaining value $|r_0|^2=1/2$ has support on a Fano incidence triple; the sum of the three coordinate magnitudes is at most one, with equality only at the target point-root projection and with matching phases. Thus the transport crosses no additional mirror, and all ten meridians lie in $C(a)$.

For any two of these ten roots, choose $p\in a$ avoiding their line incidences; at most two points are excluded. Both belong to the octagon normal to $(p,a)$. Projecting its rectangle into $a^\perp$ decreases the positive component's norm, improving both mixed-mirror bounds. Its limit reaches the hyperelliptic locus. Restoring that locus identifies both Dehn twists in the eight-point model before taking cubes: adjacent cycles meet once, and nonadjacent cycles are disjoint.

The six node circles cut the four-line smoothing into four pairs of pants, with dual graph $K_4$, and span $A=H^1(K_4;\mathbb F_3)\subset H$. Each point circle crosses its three incident edges once, forming a triangle. For $v\ne a$, let $v^*=v^*(a)$ be the opposite edge, the third line through $a\cap v$. Choose $b\in v\setminus a$ and let $m,k$ be the other two lines through $b$. For this three-chain $u_v=(r_mr_br_k)^4$, and the integral pants-boundary relations give $e_m-e_k=\pm e_{v^*}$. Its two boundary twists therefore act modulo $3$ as the inverse transvection along $e_{v^*}$, the image of $r_{v^*}^{-1}$.

Figure~\ref{fig:four-line-degeneration} displays the component and cycle incidences for the choice of normal root $n$.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line width=.4pt,draw=black,every node/.style={font=\small,text=black}]
\draw (-1.50,0)--(3.55,0);
\draw (0,-.65)--(0,3.55);
\draw (-.50,3.50)--(3.55,-.55);
\draw (-1.50,-.50)--(2.55,3.55);
\node[anchor=west] at (3.56,.10) {$L_0$};
\node[anchor=south] at (0,3.55) {$L_1$};
\node[anchor=north west] at (3.65,-.60) {$L_2$};
\node[anchor=south] at (2.55,3.55) {$L_3$};
\fill (0,0) circle[radius=.037cm];
\node[anchor=north west,inner sep=1.4pt] at (.03,-.03) {$c_1$};
\fill (3,0) circle[radius=.037cm];
\node[anchor=south west,inner sep=1.4pt] at (3.10,.08) {$c_2$};
\fill (-1,0) circle[radius=.037cm];
\node[anchor=south east,inner sep=1.4pt] at (-1.03,.03) {$c_3$};
\fill (0,3) circle[radius=.037cm];
\node[anchor=west,inner sep=1.4pt] at (.12,3.16) {$a_3$};
\fill (0,1) circle[radius=.037cm];
\node[anchor=east,inner sep=1.4pt] at (-.10,1.12) {$a_2$};
\fill (1,2) circle[radius=.037cm];
\node[anchor=west,inner sep=1.4pt] at (1.24,2) {$a_1$};
\coordinate (L0) at (7.20,1.12);
\coordinate (L1) at (5.38,.02);
\coordinate (L2) at (9.02,.02);
\coordinate (L3) at (7.20,3.38);
\draw (L1)--(L2)--(L3)--cycle;
\draw (L0)--(L1) (L0)--(L2) (L0)--(L3);
\node[anchor=north] at (7.20,.01) {$a_3$};
\node[anchor=south east] at (6.27,1.72) {$a_2$};
\node[anchor=south west] at (8.13,1.72) {$a_1$};
\node[anchor=north west,inner sep=1.4pt] at (6.25,.54) {$c_1$};
\node[anchor=north east,inner sep=1.4pt] at (8.15,.54) {$c_2$};
\node[anchor=west,inner sep=1.4pt] at (7.24,2.27) {$c_3$};
\node at (7.96,1.42) {$x_1$};
\node at (6.43,1.42) {$x_2$};
\node at (7.20,.42) {$x_3$};
\node at (9.22,2.63) {$x$};
\foreach \v in {L0,L1,L2,L3}{\draw[fill=white] (\v) circle[radius=.063cm];}
\node[anchor=north,inner sep=3pt] at (L0) {$L_0$};
\node[anchor=north east,inner sep=3pt] at (L1) {$L_1$};
\node[anchor=north west,inner sep=3pt] at (L2) {$L_2$};
\node[anchor=south,inner sep=3pt] at (L3) {$L_3$};
\end{tikzpicture}
\caption{Component incidence for the four-line degeneration with normal root $n$, and its dual graph $K_4$. Each component $L_j$ becomes a vertex; each ordinary node becomes an edge carrying the same label. The point roots $x,x_1,x_2,x_3$ label the four triangular cycles, which span a space of dimension $3$. Opposite edges are paired as $(a_i,c_i)$, and the six nodal meridians span the Lagrangian $A=H^1(K_4;\mathbb F_3)$ of Section~\ref{subsubsec:6ball-D3}.}
\label{fig:four-line-degeneration}
\end{figure}

\begin{samepage}
\subsubsection{The Hodge class and the Heisenberg extension \texorpdfstring{$C(a)$}{C(a)}}\label{subsubsec:6ball-heisenberg}

\begin{proposition}\label{prop:Ca-heisenberg}
If $Q_7 \neq 1$, then for every line root $a$,
\[
C(a) \cong H_{14}(3) \rtimes \operatorname{Sp}_6(3),
\]
where $H_{14}(3)$ is the extraspecial $3$-group of order $3^{15}$ and exponent $3$ with center $\langle r_a \rangle$ and central quotient $W$. On the seven line roots, the commutators $\kappa_v=[r_v,u_v]$ equal one nontrivial element $\kappa_L$, with $[r_v,r_w]=[u_v,u_w]=1$ and $[r_v,u_w]=\kappa_L^{\delta_{vw}}$. The dual statement holds with $\kappa_P$ on the point roots.
\end{proposition}
\end{samepage}

\begin{proof}
We first identify the central extension carried by the normal tube. For the cyclic K3 cover $w^4=f$ of a smooth plane quartic, scaling $f$ and changing plane coordinates give $\ell^{\otimes4}\cong\mathcal L$, where $\mathcal L$ is the genus-$3$ Hodge determinant bundle. The normal bundle modulo order-$4$ inertia is consequently $\mathcal L^{-1}$. The hyperelliptic divisor has class $9\lambda$, which is zero modulo $3$. The Gysin sequence therefore makes restriction on $H^2(-,\mathbb F_3)$ injective and identifies the mod-$3$ central extension class as $-\lambda$.

Pull back the Heisenberg extension by the Ceresa cocycle. Hain--Reed's integral identity $2\nu^*\phi=28\lambda\equiv\lambda\pmod3$ \cite[Theorem~7, Remark~8, Proposition~18, Remark~20]{HainReed1998}, with their primitive integral quotient form $q_W$, uses the multiplication
\[
(u,s)(v,t)=(u+v,s+t+q_W(u,v)),\qquad u,v\in W,\quad s,t\in\mathbb F_3.
\]
Its commutator form is $2q_W$, nondegenerate modulo $3$ because contraction on $\Omega\wedge H$ is multiplication by $2$. Inverting the center changes the class to $-\lambda$. The fiber injects after trivializing the line bundle over Teichm\"uller space. The Gysin sequence on the base gives a character taking value one on the full hyperelliptic meridian. Its pullback vanishes on the normal fiber. If the lift of $\eta^2$ has value $r_a^j$, twisting by $1-j$ times the character gives the required value $r_a$. Ceresa monodromy is twice Johnson on Torelli, hence surjects onto $W$ modulo $3$. With the symplectic image and fiber, it gives the required Heisenberg semidirect product.

On the restored hyperelliptic locus, the Ceresa zero section sends an arc twist to a pure mod-$3$ transvection. Lifting back to the tube changes this only by a central element of order dividing $3$. All non-separating twists are conjugate, so their cubes vanish. Humphries' upper bound now gives equality.

Its image in $Q_7$ is $C(a)$. A normal kernel $N$ meeting the center trivially must have $N\cap H_{14}(3)=1$, because every noncentral Heisenberg element has a nontrivial commutator in the center. Then $[N,H_{14}(3)]=1$, and the faithful symplectic action on $W$ forces $N=1$. The central fiber survives because $r_a\ne1$, proving the asserted isomorphism.

We next compare the cusp commutators in different tubes. In $D_3$, the element $t_v=u_vr_{v^*}\in W$ is fixed by $T_w$ for $w\ne a,v$, so $\kappa_v$ projects to $(T_v-I)t_v\in W^{U_A}=\Lambda^3A$. The tetrahedral group $S_4$ fixes this volume line: oriented edges modulo vertex differences give determinant $\operatorname{sgn}^3/\operatorname{sgn}=1$ on $A=H^1(K_4)$. Thus all $\kappa_v$ agree modulo the center of $C(a)$. Choosing two different auxiliary lines $a\notin\{v,w\}$ puts $\kappa_v\kappa_w^{-1}$ in two centers with trivial intersection, giving the global equality. For $[u_v,u_w]$, choose the auxiliary lines to avoid $v\cap w$. Then $v^*\ne w$ and $w^*\ne v$, so the cross terms commute in $D_3$; the same two-center argument gives $[u_v,u_w]=1$. The remaining cross commutators follow from the block-center relations of Proposition~\ref{prop:cusp-octagon-sym}(1).

The three-chain neighborhood has genus one and two boundaries of nonzero homology class. Its complement is therefore connected, also of genus one with two boundaries. Mayer--Vietoris makes its $H_1$ inject into that of the closed surface. The disjoint $v^*(a)$ circle, homologous to a boundary, separates the two boundaries; one side is an annulus. Thus $t_v$ is a bounding-pair map modulo cubes, with Johnson vector $\pm e_{v^*}\wedge e_m\wedge[b]$. Applying $T_v$ changes it by $\pm e_{v^*}\wedge e_m\wedge e_v\ne0$: the complementary three edges form a spanning tree, so these coedges are independent. Hence $\kappa_L\ne1$; duality gives $\kappa_P\ne1$.
\end{proof}

\subsection{Curtis--Tits relations and generation of the braid group}\label{subsec:upper-ct-gen}

The common cusp commutator supplies the remaining long-root groups. They identify the Fano subgroup; height reduction then gives the whole quotient.

\subsubsection{Long-root \texorpdfstring{$A_2$}{A2} and the Curtis--Tits subgroup \texorpdfstring{$F_4(3)$}{F4(3)}}\label{subsubsec:curtis-tits}

\begin{proposition}\label{prop:fano-f4}
If $Q_7 \neq 1$, the $14$ standard Fano meridians generate a subgroup of $Q_7$ isomorphic to $F_4(3)$.
\end{proposition}

\begin{proof}
Here a root label also denotes its meridian image, and $[g,h]=ghg^{-1}h^{-1}$. Fix $n$ and set $L_i=\langle b_i,c_i\rangle$ for $i=1,2,3$, and $L_0=\langle x,u_n\rangle$. For $\{i,j,k\}=\{1,2,3\}$ denote by $G_{jk}$ the tangential $\operatorname{Sp}_6(3)$ of the octagon normal to $(b_i,c_i)$. In $G_{12}$ the two chains $(a_j,b_j,c_j)$, $j=1,2$, give the same element $u_n$. Its symplectic image is an inverse transvection whose direction pairs by a unit with $x$ and is orthogonal to $L_1,L_2$. Thus $L_0\cong\operatorname{SL}_2(3)$ commutes with these groups; changing the normal edge gives commutation with $L_3$. Write $z_i$ for the central involution of $L_i$. Take $E_i,F_i$ in the directions of $c_i,b_i$ for $i>0$ and $E_0,F_0$ in those of $u_n,x$. Write $\lambda_i$ for the long root of $L_i$ in direction $E_i$. Normalize the pairs so that the Weyl representatives satisfy $w_iE_i=F_i$, $w_iF_i=-E_i$.

For $i=1,2,3$, let $J_i^+$ be the radical of $C(c_i)$ and $J_i^-=w_iJ_i^+w_i^{-1}$. Its six line cycles span $A_i=\langle E_j:j\ne i\rangle$, with the inverse-transvection parameter on $E_0$. For $j\ne i$, $z_j$ negates its volume vector and fixes the center. Two choices of $i\ne j$ give $z_j\kappa_Lz_j^{-1}=\kappa_L^{-1}$ exactly. Two lifts satisfying this differ by $c_i^s$ with $2s=0$, hence coincide. Conjugating by the $w_j$ gives $16$ consistently lifted order-$3$ subgroups indexed by $\frac12(\epsilon_0\lambda_0+\cdots+\epsilon_3\lambda_3)$.

Take the simple roots
\[
\alpha=\tfrac12(\lambda_0+\lambda_1+\lambda_2+\lambda_3),\quad
\beta=-\lambda_1,\quad
\gamma=\tfrac12(\lambda_1-\lambda_0),\quad
\delta=\tfrac12(\lambda_0-\lambda_2).
\]
The two octagons containing the chain $x,a_j,b_j,c_j$ give the same subgroup $\operatorname{Sp}_4(3)$ on the planes of $L_0$ and $L_j$. Indeed, the chain contains $u_n=(a_jb_jc_j)^4$, and the direction of $a_j$ pairs nontrivially with both $x$ and $b_j$. Its orbit under $L_0\times L_j$ gives all transvections with nonzero components in both planes. Together with the transvections in each plane these generate $\operatorname{Sp}_4(3)$. Choosing signs successively to make adjacent pairings one gives a symplectic identification of the two chain spans carrying each generator to itself.

In $G_{12}$ take $x_\beta(1)=b_1$ and $x_{-\beta}(1)=c_1^{-1}$. The simple roots $\beta,\gamma,\delta$ give the standard $C_3(3)$ relations. The chains for $j=1,2$ carry the root groups for $\pm\gamma,\pm\delta$, respectively. Hence the determinant-one actions on the volume vector for $\pm\alpha$ hold in both tubes $2,3$ for $\gamma$ and in both tubes $1,3$ for $\delta$. In each case the two centers intersect trivially, giving commutation in $Q_7$.

It remains to identify the long-root $A_2$ for $\alpha,\beta$. Write $X_{ij}=I+E_{ij}$ in $\operatorname{SL}_3(3)$ to fix the signs, and set
\[
\begin{aligned}
x_+&=\kappa_L\leftrightarrow X_{12},&
b&=b_1\leftrightarrow X_{23},&
\bar b&=c_1^{-1}\leftrightarrow X_{32},\\
w&=b\bar b^{-1}b,&
z_+&=(wx_+w^{-1})^{-1}\leftrightarrow X_{13}.&&
\end{aligned}
\]
Orient the $(-,+,-,-)$ generator $z_-$ so that $[x_+,z_-]=\bar b^{-1}$ in $J_1^+$, corresponding to $X_{31}$, and set $x_-=wz_-w^{-1}\leftrightarrow X_{21}$. In the second and third positive tubes, $x_+,z_+$ form the standard two-dimensional module for $L_1$ and commute, since their volume vectors differ in only one axis. The negative tubes give the analogous relation. In the first positive tube the complementary volume vectors give $[x_+,z_-]=\bar b^{-1}$; conjugating by $w$ gives $[x_-,z_+]=b$. The remaining non-opposite commutators are the standard $L_1$-actions or zero Heisenberg pairings. These are the six-root Steinberg relations for $A_2(3)$ \cite[\S6]{Steinberg}, so the subgroup is a nontrivial quotient of the simple group $\operatorname{SL}_3(3)$ and hence isomorphic to it.

The Curtis--Steinberg--Tits presentation \cite{Curtis1965,Tits1974} gives $\Phi:F_4(3)\to Q_7$, injective by simplicity. Its common Levi $G_{12}$ has an $x_+$-orbit spanning the Johnson module of $C(c_3)$. Commutators recover the center, hence all of $C(c_3)$. Since the ambient $w_3$ centralizes $G_{12}$, the same orbit argument for $x_-$ recovers the negative center $b_3$. We obtain all seven line meridians and $x,x_3,b_1,b_2,b_3$. The remaining two occur in the octagons
\[
\begin{aligned}
&(x_1,c_2,x_3,c_1,b_1,n,b_3,c_3), &&\text{normal edge }(x,a_2),\\
&(x_2,c_1,x_3,c_2,b_2,n,b_3,c_3), &&\text{normal edge }(x,a_1).
\end{aligned}
\]
By Proposition~\ref{prop:cusp-octagon-sym}(2), each list is the image of the circular half twists of $B_8$. In each list, all but the first already lie in $\operatorname{im}\Phi$. Removing the first circular edge leaves a seven-edge chain, whose half twists generate $B_8$; hence the omitted half twist is a word in the other seven. This recovers $x_1$ and $x_2$, and therefore all $14$ Fano meridians.
\end{proof}

\subsubsection{Height reduction at a cusp on the mirrors}\label{subsubsec:cusp-gen}

We now lift the arithmetic height reduction to based meridians. This gives generation of the full braid group and completes the upper bound.

\begin{theorem}\label{thm:ord-gen}
The $14$ standard Fano meridians generate $G_7$ as a group. Consequently, $Q_7 \in \{1, F_4(3)\}$.
\end{theorem}

\begin{proof}
Fix $e=e_n$ and $f=-ix-e$. Transport the fourteen generators up the vertical path from $\tau$ to a basepoint $o$ of height $>1$ and denote their subgroup by $M_{14}$. Write $B_t$ for the open horoball of height $>1/t$ and $B_t^\circ=B_t\setminus\mathcal H_7$. Only cusp mirrors meet $B_1$. Horizontal projection of $B_1^\circ$ has contractible fibers over the product of three affine mirror complements. In each factor the half twists of Proposition~\ref{prop:cusp-octagon-sym}(1) generate the horizontal orbifold group, which contains the fundamental group of the complement before taking the quotient. The common full twist supplies the vertical generator. Thus $M_{14}$ contains the image of $\pi_1(B_1^\circ,o)$ and lifts of the cusp transformations used in Proposition~\ref{prop:arith-gen}.

At shell $t$ the induction hypothesis gives us all pure loops in $B_t^\circ$ and, for each reflection $R$ used to reduce that shell, a path from $o$ to $Ro$ in $M_{14}$ of the following form. Follow a tail in $B_t^\circ$ to a regular point near the old mirror, turn through a small quarter-circle and follow the reflected tail backwards. The whole turn lies in $B_t\cap R(B_t)$. Changing the tail within $B_t^\circ$ conjugates this lift by a known pure loop. We prepare two families of tails, one at height approaching $1$ and the other at height approaching $1/2$.

For the first shell, consider $r_x$. Put $Y=(y_\tau,y_\tau,y_\tau)$, $c_0=2-\sqrt2$, $a_0=(1+\sqrt2)/2$, and use $(sY,-i-\eta\pi)$ with $0<s\le1$, $\eta\ge\max(0,a_0s-1)$. Its height $H=1+2\eta-\frac32c_0s^2\ge1-3c_0/(2a_0^2)>1/4$ excludes higher shells. Its horizontal coordinates remain inside the cusp triangles. A first-shell center $\lambda\in N$ requires $\Re h(\lambda,sY)-\|\lambda\|^2/2=2\eta$. The Voronoi inequality makes the left side negative for $s<1$, $\lambda\ne0$; at $s=1$ it is nonpositive while $\eta>0$. The remaining imaginary equation selects only $x$. For a second-shell center with $r=1$ or $3$ nonzero blocks, nearest signed unit or half-unit coordinates give
\[
D^2\ge3c_0s^2+r(1-\sqrt2s),\qquad
2H+D^2-1\ge1+4\eta+r(1-\sqrt2s)>0.
\]
The last inequality follows on either side of $s=1/a_0$, excluding these mirrors too. Starting with $\eta$ large, decrease $s$ and then approach $\eta=0$ from above. For fixed small $s>0$ the foot on $x^\perp$ has height $1-\tfrac32 c_0s^2$, arbitrarily close to $1$. The region just described deforms the original tail to this one. Hence a turn at $x$ can be made inside any $B_t$ with $t>1$. Cusp conjugation gives all first-shell lifts.

For the three-block part of the second shell use $r_n$. The orthogonal-axis box of Section~\ref{subsubsec:6ball-D3} transports its foot towards $[e+n]$. On the segment from $\tau$ to this point the height tends to $1/2$ from above, by strict convexity of the horoball. In a small polydisc at this foot the line mirrors are coordinate hyperplanes. Perturb the foot on $n^\perp$ off the other axes, keeping height $>1/t$, and take the short turn there. This gives the required lifts for every $t>2$. The one-block part of this same shell will be treated using first-shell reflections alone.

Let $r=(\lambda;m,z)$ have shell $t=|m|^2$, and let $p$ be the tangency point of $r^\perp$ with the horoball of height $1/t$. For a lower-shell root $s$, put
\[
t_s=|m_s|^2\in\{1,2\},\qquad q=t_s/t,\qquad
D=\|\lambda/m-\lambda_s/m_s\|,\qquad w=(m_s/m)h(s,r)/2.
\]
The identity $\Re(w-q)=(1-q)/2-t_sD^2/4$ controls the horizontal contribution. If $D^2\le2(1-q)/t_s$, a vertical shift gives $w=q+x+iy$ with $0\le x\le(1-q)/2$ and $|y|\le1/2$. Choosing the tetraflection or its inverse according to the sign of $y$, we obtain
\[
\left|\frac{h(R_s^{\varepsilon}e,p)}{h(e,p)}\right|^2
=1+2(x^2+|y|^2-x-|y|)\le1,\qquad \varepsilon\in\{1,-1\}.
\]
Equality requires $x=y=0$. In that case, replacing $p$ by $r$ gives the strictly smaller ratio $1+2(q^2-q)<1$. Thus the reflected horoball either contains $p$ or reaches the mirror closer while keeping $p$ on its boundary.

For a one-block second-shell root, the nearest first-shell center has $D_1^2=1=2(1-q)$. For $t>2$, let $D_1,D_2$ be the distances to the nearest lattice and triple-hole centers. They satisfy $D_2^2\le3-D_1^2$, $tD_1^2\in2\mathbb Z$, and $tD_2^2\equiv t\pmod2$. If $D_1^2<2$, integrality gives $D_1^2\le2-2/t$; if $D_1^2>2$, it gives $D_2^2\le1-2/t$. When $D_1^2=2$, the same bound holds unless $D_2^2=1$.

This last equality forces all three coordinates to be face orthocenters of the $D_4$ Voronoi cells, with denominators supported at $2$ and $3$. After translation, $\|\lambda\|^2=2t$ and $2=\|\lambda\|^2+2\Re(\bar z\pi m)$. Thus $g=\gcd(\Re(\pi m),\Im(\pi m))$ divides $1-t$ and $2t$, hence divides $2$. If $g=2$, then $\pi\mid m$ and $t$ is even, contradicting $2\mid1-t$. So $g=1$ and neither $\pi$ nor $3$ divides $m$. No nonlattice face orthocenter can scale into $D$, including its index-two condition in $\mathbb Z^4$.

We apply these estimates with $B=B_t$ just before a new shell. Take a small ball $U$ at $p$ meeting only mirrors through $p$. In coordinates centered at $p$, write $\ell=0$ for the tangent mirror and $\Re\ell>0$ for the old half-space. The central arrangement complement splits by
\[
 v\longmapsto (v/\ell(v),\ell(v))\ \in\
 \biggl(\{\ell=1\}\setminus\bigcup_{J\ne\ker\ell}J\biggr)\times\mathbb C^*,
\]
where $J$ runs over the local mirrors. The old half-space contains the first factor at every positive real level, and compact paths there scale into $B\cap U$. Thus only a generator of the second factor, a pure meridian of the tangent mirror, remains to be supplied \cite[cf. Lemma~2.3]{AllcockBasak2014}.

For the initial mirrors $x,n$ and their cusp translates this is the fourth power of the chosen lift, with tail approaching the tangent point from inside $B$. For all other mirrors the estimates give a lower-shell reflection $R$ or its inverse such that
\[
 B\cap R(B)\cap U\ne\varnothing,\qquad
 R(B)\cap U\cap r^\perp\ne\varnothing .
\]
Indeed, in the boundary case the strict inequality for $r$ makes $R(B)$ enter $r^\perp$ arbitrarily near $p$. The two horoballs have a common interior point on the old reflecting mirror, so a segment towards it also enters their intersection near $p$.

\enlargethispage{-1pt}
Split the known lift at a joining point in $B\cap R(B)$. Its two pieces lie in $B$ and $R(B)$ respectively. Insert a path followed by its inverse in the connected mirror complement of this intersection to move the join into $U$. A small meridian in $R(B)\cap U$, reached from this join, is now the conjugate by the lift of a pure loop in $B$. This supplies the missing generator with its tail, as in the proof of \cite[Lemma~3.1]{AllcockBasak2014}. Van Kampen gives all pure loops after crossing the shell, and the prepared turns are then available for the next step.

The shell heights are discrete away from zero and a loop is compact. It follows that $M_{14}$ contains the full pure group. Its arithmetic projection is onto by Proposition~\ref{prop:arith-gen}, so $M_{14}=G_7$. Proposition~\ref{prop:fano-f4} now gives the asserted alternative for $Q_7$.

\end{proof}

\section{Lower bound for the Gaussian \texorpdfstring{$7$}{7}-ball: \texorpdfstring{$Q_7 \twoheadrightarrow F_4(3)$}{Q7 ↠ F4(3)}}\label{sec:lower}

To select the nontrivial branch of the upper bound, we construct a representation of a finite-index marking subgroup and descend it to $G_7$. The construction uses the K3 interpretation of an overlattice of $L$. We first specify the finite group in which the monodromy takes values.

\subsection{Mod-\texorpdfstring{$3$}{3} Chevalley model and marked generators}\label{subsec:chevalley}

Construct $\mathfrak e_6(\mathbb F_3)$ with $x_r(t)=I+t\operatorname{ad}(e_r)+2t^2\operatorname{ad}(e_r)^2$ and $[e_r,e_{-r}]=-h_r$. Let $\tau_{E_6}$ exchange simple-root indices $0\leftrightarrow4$, $1\leftrightarrow3$, with short-root vectors $e_r+\tau_{E_6}(e_r)$. The $24$ fixed roots and $24$ orthogonal pairs generate $F_4(3)$, preserving the $26$-dimensional $(-1)$-eigenspace. Both the action on the full $78$-dimensional algebra and its restriction to this eigenspace are nontrivial, hence faithful by simplicity. We may therefore test a word in either representation.

Choose four mutually orthogonal long roots $\lambda_0 = (0,0,0,0,0,1)$, $\lambda_1 = (0,1,2,1,0,1)$, $\lambda_2 = (1,1,2,1,1,1)$, $\lambda_3 = (1,2,2,2,1,1)$ in the $E_6$ simple-root basis, set $(\epsilon_1,\epsilon_2,\epsilon_3) = (1,-1,1)$, $s_i = x_{(\lambda_0 - \lambda_i)/2}(1)$, and define
\[
x = x_{-\lambda_0}(1), \quad b_i = x_{-\lambda_i}(\epsilon_i), \quad c_i = x_{\lambda_i}(\epsilon_i), \quad
a_i = s_i c_i s_i^{-1}, \quad x_i = s_j s_k x s_k^{-1} s_j^{-1},
\]
where $\{i,j,k\}=\{1,2,3\}$ and $n$ is recovered from a chordless octagon containing it. These $14$ elements have order $3$ and satisfy the Heawood and octagon relations. The element $(a_1b_1)^3$ is an involution.

For Section~\ref{subsec:chart}, we also fix six matrices $A, B, C, Z, D, H \in \mathrm{GL}_{26}(\mathbb{F}_3)$.

\begin{proposition}\label{prop:six-gen-f4}
The six matrices $A, B, C, Z, D, H$ belong to $F_4(3)$ and generate the entire group $F_4(3)$.
\end{proposition}

\begin{proof}
Each matrix is a product of Chevalley root elements. The elements $C,D$ are opposite long-root elements, and $A,B$ are long-root elements. Root-element conjugations take $Z$ into a symplectic Levi subgroup and $H$ into a long-root centralizer $U_D\rtimes\operatorname{Sp}_6(3)$, where $U_D$ is its Heisenberg radical. The generated subgroup contains elements of orders $41$ and $73$. By Craven's classification \cite[Theorem~1.1, Tables~1 and~7]{Craven2023}, no proper maximal subgroup of $F_4(3)$ has order divisible by both primes. The six matrices therefore generate $F_4(3)$.
\end{proof}

\subsection{Overlattice \texorpdfstring{$T$}{T}, finite markings, and the K3 double-plane model}\label{subsec:period}

\subsubsection{The \texorpdfstring{$15$}{15} and \texorpdfstring{$1{,}071$}{1,071} markings}\label{subsubsec:markings}

On $V = L/\pi L \cong \mathbb{F}_2^8$, the quadratic form $q(\bar{r}) = h(r,r)/2 \pmod{2}$ has minus type ($O_8^-(2)$), with $136$ non-isotropic vectors and $1{,}071$ totally isotropic $2$-planes $I$. The reductions of the $14$ Fano tetraflections generate $O_8^-(2)$ and act transitively on both sets.

Each totally isotropic $2$-plane $I \subset V$ defines an index-$4$ overlattice
\[
T = \pi^{-1}\widetilde I \cong E_8^{\mathcal{G}} \perp D_4^{\mathcal{G}} \perp H_\pi,\qquad \widetilde I=\{v\in L:v\bmod\pi L\in I\},
\]
with $|T^\vee/T|=16$ and trivial $i$-action on this discriminant group. In this section, write $W=(T/\pi T)/\operatorname{rad}(h\bmod\pi)$ for the resulting four-dimensional symplectic space. The $E_8^{\mathcal G}$ summand maps onto $W$. For a representative $z$ there, adjoining the $H_\pi$ coordinates $(1,1-h(z,z)/2)$ gives a root with~the same image in $W$. Its biflection induces the symplectic transvection in that direction whenever the image is nonzero. Thus $\mathrm U(T)$ induces $\operatorname{Sp}_4(2)\cong S_6$ on $W$. Since $L$ is the inverse~image of a Lagrangian plane, the fifteen such inverse images are isometric to $L$.

The two marking counts concern opposite directions: a fixed $L$ has $1{,}071$ choices of overlattice $T$, while a fixed $T$ contains fifteen copies of $L$. We construct the representation with a copy $L\subset T$ retained, then use the first count to descend to the original ball quotient.

We shall also need the orbits of mirrors under $\mathrm U(T)$. Every root of $T$ belongs to one of the fifteen sublattices, since its image in $W$ lies in a Lagrangian. We may therefore take the root in $L$ and vary $I$. By Proposition~\ref{prop:arith-gen} we may fix the root $r$ in a $D$ summand. Put $a=\bar r\in V$, so $q(a)=1$, and write $b$ for the polar form of $q$.

The complement $r^\perp\cap L\simeq[2]\perp2D\perp H_\pi$ reduces onto $a^\perp$ by primitivity and dimension. Every class of value one there lifts to a root. Indeed, if a hyperbolic coordinate is nonzero modulo $\pi$, set it equal to one and vary the other by multiples of $\pi$ to change the norm by multiples of four. If both residues vanish, take coordinates $(\pi,\pi k)$ with $k\in\mathbb Z$. The resulting tetraflections fix $r$ and induce all symplectic transvections on $a^\perp/\langle a\rangle$, since the two lifts of each direction differ in $q$-value. The kernel of $O(V)_a$ on this quotient fixes $a^\perp$ pointwise and consists of the identity and $x\mapsto x+b(x,a)a$, the latter induced by $R_r$. Thus the root-line stabilizer induces $O(V)_a$.

By Witt extension the two orbits of flags $(a,I)$ are distinguished by whether $I\subset a^\perp$. An isometry of flags extends to the corresponding overlattices by $T=\pi^{-1}\widetilde I$. Consequently the two mirror orbits in $T$ have pairing ideals $\pi\mathcal G$ and $\mathcal G$, respectively.

\subsubsection{K3 double planes, quadratic differentials, and discriminant branches}\label{subsubsec:k3-model}

Embed $(-T)_{\mathbb{R}}$ primitively into the K3 lattice $\Lambda_{\mathrm{K3}}$ with orthogonal complement $S = U(2) \oplus D_4(-1)$ \cite[Table~5]{ArtebaniSarti2011}, spanned by six $(-2)$-classes $E, E_1, \dots, E_5$ ($E \cdot E_j = 1$) and polarization $H = 2E + \sum_{j=1}^5 E_j$ ($H^2 = 2$).

\begin{proposition}\label{prop:k3-mirror}
\begin{enumerate}
\item The orbifold quotient $(\mathbb{B}(T)\setminus\mathcal{H}_T)/\mathrm{PU}(T)$ is naturally isomorphic to the moduli stack of K3 double planes
\[
X : w^2 = x\bigl(f_5(y,z) + x^2 f_3(y,z) + x^4 f_1(y,z)\bigr), \qquad \sigma : (x,w) \mapsto (-x, iw),
\]
branched along a smooth quintic $C$ transverse to $\{x = 0\}$ (modulo the scalar stabilizer), and equivalently to the quadratic-differential stratum $\mathbb{P}\mathcal{Q}_2(1^5,-1)$ via $u = x^2$ on the genus-$2$ curve $D : Y^2 = f_3^2 - 4 f_1 f_5$ with simple pole $P$ over $\{f_1 = 0\}$.
\item The space $W$ identifies naturally with $H_1(D, \mathbb{F}_2)$ so that the $15$ sublattices $L \subset T$ correspond to the $15$ pairings of the six Weierstrass points of $D$. Under this dictionary:
\begin{itemize}
\item a double root of $f_5$ yields a local $D_4$-tetraflection in $T$ acting trivially on $W$, hence a true $L$-mirror in all $15$ markings (with positive loop cubed killed in $Q_7$);
\item a double root of $d = f_3^2 - 4f_1 f_5$ yields a biflection along a divisibility-$1$ root $r \in T$ acting on $W$ as a symplectic transvection along $v = \bar{r} \neq 0$: it stays a true $L$-mirror (positive loop $= \mu^2$) for the $3$ markings containing $v$, and forms $6$ two-cycles of missing ($T \setminus L$) mirrors whose lifted double loops contract.
\end{itemize}
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Let $[\omega]\in\mathbb B(T)\setminus\mathcal H_T$, and choose a Weyl chamber making $H$ nef and the $E_j$ effective. A root orthogonal to $H,\omega$ decomposes as $s+t\in S^\vee\oplus(-T)^\vee$, where
\[
s=\tfrac12\sum n_jE_j,\qquad \sum n_j\equiv0\pmod2,\qquad \sum n_j^2\le4.
\]
If $t\ne0$, either $s=0$, $t^2=-2$, or $s^2=t^2=-1$ and $\pi t\in T$ is a root, since $i$ acts trivially on the discriminant group. Both contradict the exclusion of $T$-mirrors. For $t=0$ only $\pm E_j$ remain, so $H-\epsilon\sum E_j$ fixes an ample chamber for small $\epsilon>0$.

An isotropic class of $H$-degree one would instead have $s=\frac12(H+\sum n_jE_j)$ with odd sum. Negativity forces exactly one $n_j=\pm1$ and $t=0$, but this half-sum does not belong to the primitive lattice $S$. Thus $|H|$ is base-point-free. Also, a decomposition of $E$ would leave an irreducible component $E-\sum k_jE_j$ of square $-2-2\sum(k_j+k_j^2)$; adjunction forces all $k_j=0$. Hence $E$ is irreducible.

Since $i$ acts trivially on $D(T)$, it extends fixing $S$ and the ample chamber; Torelli realizes it as $\sigma$. The double-plane involution fixes $S$, and its quotient is the plane blown up at the five contracted nodes. Its invariant cohomology is therefore $S_{\mathbb Q}$, so it equals $\sigma^2$ by Torelli. The degree-one curve $E$ maps to a branch line. The induced plane involution fixes its five marked points, hence is $x\mapsto-x$; the residual quintic is even, smooth, and transverse to the line.

These smooth transverse equations form a connected Zariski open set in a vector space. Join the equation just obtained to any other member by a path in this open set. Transport a numbering of the five transverse intersection points along the path and resolve the five nodes along their sections. The automorphism $\sigma$ lifts, and Gauss--Manin transport identifies its action and the classes $H,E_j$ at the two ends. Thus every member has Gaussian complement $T$, independently of the numbering at the endpoint. An additional algebraic root of $T$ would be effective up to sign and contracted by $H$, contrary to the five-node description. This proves the converse.

The discriminant form of $S$ is the even subsets of five labels. Its five nonzero isotropic elements are the four-element subsets and span $D(S)$, so its automorphisms are exactly the $S_5$ permuting the $E_j$. Every unitary period identification therefore extends preserving the chamber. Torelli gives the orbifold equivalence, with projectivization rigidifying $\langle\sigma\rangle=\mu_4$ and retaining other stabilizers.

On the genus-$2$ quotient, the corresponding quadratic differential is
\[
q=u(dt/Y)^2,\qquad u=\frac{Y-f_3}{2f_1}.
\]
Its five zeros and pole are simple; when the pole is Weierstrass, $Y$ is a local parameter and gives the same pole order. Conversely, given $(D,P,[q])$, choose $f_1$ to vanish below $P$ and write $q=u(dt/Y)^2$. After scaling, the hyperelliptic trace and norm of $u$ recover $-f_3/f_1$ and $f_5/f_1$. This recovers the double-plane equation, including coordinate changes and scalar equivalence, and identifies the stated quadratic-differential stratum \cite{Lanneau2008}.

(2) Along a double root of $f_5$, scaling $w^2=x(x^2+t^2-s)$ multiplies the residue form by $s^{1/4}$. Its tetraflection has $h(r,T)\subset\pi\mathcal G$, so $r\in L$ for every marking. A double root of $d$ instead gives two $\sigma$-swapped nodes and a biflection. If its root had divisibility $\pi$, the associated tetraflection would act nontrivially on $D(T)$: a dual vector pairing to $1$ changes by the nonzero class $r/\pi$. Its extension therefore permutes the five $E_j$ nontrivially. Weyl reflections in the two new exceptional roots restore the chamber while fixing $H$ and the old $E_j$. Torelli would then give a projective symmetry permuting five generic points on their line, a contradiction. Thus the root has divisibility one, and its transvection fixes three Lagrangians and pairs the other twelve.

First suppose $P$ is non-Weierstrass. The nonzero-pole chart is $\mathbb A^3$ minus its zero-collision divisor, whose meridians act trivially on $W$. Place $P$ at infinity and fix the leading square-root sign. The base is six finite branch points modulo the connected affine group. Its half twists act as involutions, so the action factors through $S_6$. It is onto $\operatorname{Sp}_4(2)$ by the full unitary action and surjectivity on $\pi_1$ when the omitted pole divisor is restored. Both groups have order $720$. A transvection exchanges two odd quadratic forms, excluding the outer automorphism and identifying pairings with Lagrangians. The Weierstrass filling below extends the identification across that divisor.
\end{proof}

Figure~\ref{fig:fifteen-markings} displays the finite geometry of the local marking action.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,scale=1.18,draw=black,line width=.4pt,every node/.style={font=\small,text=black}]
\draw[line width=.4pt] (-1.204960,-1.658485)--(-1.949666,0.633485);
\draw[line width=.4pt] (-0.773632,1.064813) arc[start angle=108,end angle=288,radius=1.251763cm];
\draw[line width=.4pt] (1.949666,0.633485)--(-1.577313,-0.512500);
\draw[line width=.4pt] (1.949666,0.633485)--(1.204960,-1.658485);
\draw[line width=.4pt] (-0.000000,-1.316181) arc[start angle=252,end angle=432,radius=1.251763cm];
\draw[line width=.4pt] (-1.949666,0.633485)--(1.577313,-0.512500);
\draw[line width=.4pt] (0.773632,1.064813) arc[start angle=396,end angle=576,radius=1.251763cm];
\draw[line width=.4pt] (1.204960,-1.658485)--(-0.974833,1.341742);
\draw[line width=.4pt] (1.204960,-1.658485)--(-1.204960,-1.658485);
\draw[line width=.4pt] (-1.251763,-0.406722) arc[start angle=540,end angle=720,radius=1.251763cm];
\draw[line width=.4pt] (1.251763,-0.406722) arc[start angle=684,end angle=864,radius=1.251763cm];
\draw[line width=.4pt] (-1.204960,-1.658485)--(0.974833,1.341742);
\draw[line width=1pt] (-1.949666,0.633485)--(0.000000,2.050000);
\draw[line width=1pt] (0.000000,2.050000)--(-0.000000,-1.658485);
\draw[line width=1pt] (0.000000,2.050000)--(1.949666,0.633485);
\draw[fill=black,line width=.4pt] (0.000000,2.050000) circle[radius=.053cm];
\node[anchor=south,fill=white,inner sep=.4pt] at (0.000000,2.170000) {$12$};
\draw[fill=white,line width=.4pt] (-1.577313,-0.512500) circle[radius=.053cm];
\node[anchor=east,fill=white,inner sep=.4pt] at (-1.700950,-0.552672) {$16$};
\draw[fill=white,line width=.4pt] (1.251763,-0.406722) circle[radius=.053cm];
\node[anchor=west,fill=white,inner sep=.4pt] at (1.168057,-0.211291) {$13$};
\draw[fill=white,line width=.4pt] (-1.204960,-1.658485) circle[radius=.053cm];
\node[anchor=north,fill=white,inner sep=.4pt] at (-1.275494,-1.755567) {$23$};
\draw[fill=white,line width=.4pt] (1.577313,-0.512500) circle[radius=.053cm];
\node[anchor=west,fill=white,inner sep=.4pt] at (1.700950,-0.552672) {$26$};
\draw[fill=white,line width=.4pt] (-0.773632,1.064813) circle[radius=.053cm];
\node[anchor=east,fill=white,inner sep=.4pt] at (-0.820785,0.857505) {$24$};
\draw[fill=white,line width=.4pt] (1.949666,0.633485) circle[radius=.053cm];
\node[anchor=west,fill=white,inner sep=.4pt] at (2.063793,0.670567) {$34$};
\draw[fill=white,line width=.4pt] (-0.974833,1.341742) circle[radius=.053cm];
\node[anchor=south,fill=white,inner sep=.4pt] at (-1.051245,1.446915) {$36$};
\draw[fill=white,line width=.4pt] (-0.000000,-1.316181) circle[radius=.053cm];
\node[anchor=west,fill=white,inner sep=.4pt] at (0.160000,-1.176181) {$35$};
\draw[fill=white,line width=.4pt] (-1.949666,0.633485) circle[radius=.053cm];
\node[anchor=east,fill=white,inner sep=.4pt] at (-2.063793,0.670567) {$45$};
\draw[fill=white,line width=.4pt] (-0.000000,-1.658485) circle[radius=.053cm];
\node[anchor=north,fill=white,inner sep=.4pt] at (-0.000000,-1.788485) {$46$};
\draw[fill=white,line width=.4pt] (0.773632,1.064813) circle[radius=.053cm];
\node[anchor=east,fill=white,inner sep=.4pt] at (0.561899,1.045596) {$14$};
\draw[fill=white,line width=.4pt] (1.204960,-1.658485) circle[radius=.053cm];
\node[anchor=north,fill=white,inner sep=.4pt] at (1.275494,-1.755567) {$15$};
\draw[fill=white,line width=.4pt] (0.974833,1.341742) circle[radius=.053cm];
\node[anchor=south,fill=white,inner sep=.4pt] at (1.051245,1.446915) {$56$};
\draw[fill=white,line width=.4pt] (-1.251763,-0.406722) circle[radius=.053cm];
\node[anchor=west,fill=white,inner sep=.4pt] at (-1.069172,-0.515629) {$25$};
\end{tikzpicture}
\caption{The symplectic doily $W(3,2)$ for the $15$ markings of Proposition~\ref{prop:k3-mirror}. Points are the duads $ij$ of six Weierstrass labels; each three-point line is a perfect matching, hence a Lagrangian plane in $W$. The three bold lines through $v=12$ are precisely the Lagrangians fixed by the transvection $T_v$ corresponding to $(12)$; the other twelve form six exchanged pairs. Segments and semicircles both denote incidence lines; unmarked crossings are not points.}
\label{fig:fifteen-markings}
\end{figure}

\subsection{Generic affine chart, backfilling, and the marked surjection \texorpdfstring{$\rho_{K_I}$}{ρ(Kᵢ)}}\label{subsec:chart}

We construct the representation first on the chart where the pole $P$ is non-Weierstrass. Placing $P$ at infinity represents $(D,P,[u])$ by a monic cubic $a(t)$ and a monic sextic $d(t)$, with $f(t)=a(t)^2-d(t)$ of degree at most $5$. Their coefficients form an affine nine-space. Varying the constant term of $d$ gives the vertical coordinate $w$ and leaves an eight-dimensional base. The generic vertical fiber has nine punctures, cut out by
\[
P_d(w)=\operatorname{disc}_t(d+w),\qquad P_f(w)=\operatorname{disc}_t(f-w).
\]
Set $u_0=(357+596i)/1000$ and take the following line in the base:
\[
\begin{aligned}
a_v(t) &= t^3 + t^2 + (2+2u_0)t + u_0 + v(t^2+2t+3),\\
d_v(t) &= t^6 - t^5 - t - 1 + u_0(t^4+2t^3+t^2+3t)\\
       &\qquad {}+ v(t^5+4t^4+2t^3+5t^2+t).
\end{aligned}
\]
Writing each factor by its degree and multiplicity, the three projection polynomials have patterns
\[
\begin{aligned}
\operatorname{disc}_wP_d &: (18,2),(8,3),&
\operatorname{disc}_wP_f &: (17,2),(12,3),\\
\operatorname{Res}_w(P_d,P_f)&: (70,1),(7,2).&&
\end{aligned}
\]
Their total degrees $60,70,84$ are generic. The six factors are squarefree, mutually coprime, and coprime to $L(v)=v+3$, the leading coefficient of $f_v$. Thus the line belongs to the connected open set of transverse generic lines. Its $132$ collision values and one degree-drop value $L=0$ give generating base meridians by Zariski--Lefschetz.

Over the regular base, the nine-punctured fibers form a bundle. On $L\ne0$, the outer section $w=1+\max_j|w_j|$ extends across finite collisions. Van Kampen kills their section meridians and imposes the corresponding Artin actions. At $L=0$, choose a finite section $w_0$ avoiding the remaining critical values and connect it to the outer section. Its contractible local loop gives the degree-drop relation, including this connecting fiber word. Restoring the finite divisors leaves affine eight-space minus $L=0$, with group $\mathbb Z$. The original section makes base relations pure; their zero exponent in the remaining generator makes them automatic. Higher-codimension strata add no relations, completing the chart presentation.

By Section~\ref{subsubsec:6ball-D3} we have $\Gamma=\mathrm{PU}(L)$. Let $K_I\le G_7$ be the stabilizer of the marking $I$, of index $1{,}071$.

\begin{proposition}\label{prop:rho-K}
The model of Proposition~\ref{prop:six-gen-f4} induces a surjection $\rho_{K_I}:K_I\twoheadrightarrow F_4(3)$. For every positive true-mirror meridian $\mu$, its image if $\mu\in K_I$, or that of $\mu^2$ otherwise, is a nontrivial long-root element. All $15$-marking transitions lie in $F_4(3)$. At the $f_1\to0$ degeneration, the transition $E$ for the unique marking sharing all three vanishing pairs is an involution with $\operatorname{rank}(E-I)=12$.
\end{proposition}

\begin{proof}
Use the path groupoid on the fifteen markings, choosing a spanning tree to identify its fibers. The six matrices represent closed Schreier words at one marking (Appendix~\ref{app:comp}). The $132$ collision relations and the degree-drop relation hold in this groupoid; its stabilizer image is $F_4(3)$ by Proposition~\ref{prop:six-gen-f4}. The residual $\operatorname{Aff}_1(\mathbb C)$ loop fixes every marking and centralizes each stabilizer, so its image is trivial. The representation descends through the coordinate quotient.

The Weierstrass relation fills the omitted pole locus. The $60$ $f$-lifts and $15$ retained $d$-lifts are nontrivial long-root elements, while the $60$ missing-mirror double loops are trivial. By Section~\ref{subsubsec:markings} and Proposition~\ref{prop:k3-mirror}, every mirror meridian downstairs is conjugate to one of the two types $f,d$. Lifting the conjugating path transports the marking as well. Thus the double loops just computed normally generate the kernel of filling all mirrors of $T$ absent from $L$. The resulting orbifold group is $K_I$, and the $135$ transport squares identify its local representations.

Each transition normalizes $F_4(3)$ and fixes the invariant line of the $26$-dimensional module in characteristic three pointwise. Since $\operatorname{Out}(F_4(3))=1$ and its linear centralizer consists of scalars, it is a group element times a scalar. Perfectness makes the group act trivially on that line, so the scalar is one. The local power products have lengths $4,3,2$ for markings sharing $0,1,3$ vanishing pairs; the last gives $E^2=I$ and $\operatorname{rank}(E-I)=12$.
\end{proof}

\subsection{Local \texorpdfstring{$D_4$}{D4}-marking orbits and power-separation descent}\label{subsec:descent}

The representation $\rho_{K_I}$ retains a marking. To descend it, we examine the normal braid group of each incident Fano pair and extend the representation from its marking stabilizers. These local extensions will separate the square and cube of each meridian in the induced representation.

\subsubsection{The three \texorpdfstring{$D_4$}{D4}-orbits and local cubic extensions}\label{subsubsec:d4-ext}

Let $D \cong D_4^{\mathcal{G}}$ be spanned by an incident Heawood pair, splitting $L = D \perp K_5$ with $P_D = D/\pi D \subset V$ anisotropic. Classifying the $1{,}071$ isotropic $2$-planes $I \subset V$ by the projection rank $r \in \{0,1,2\}$ onto $P_D$, the reductions of norm-$2$ roots of $D$ and $K_5$ generate $\mathrm{O}(P_D) \times \mathrm{O}(P_D^\perp)$ and partition the $1{,}071$ markings into exactly three $\operatorname{Stab}_{\mathrm{U}(L)}(D)$-orbits of sizes $105$ ($r=0$, $S_3$-orbit size $1$), $630$ ($r=1$, $S_3$-orbit size $3$), and $336$ ($r=2$, $S_3$-orbit size $6$). Thus it suffices to analyze one geometric model per rank $r \in \{0,1,2\}$.

Recall by Bruhat decomposition in $F_4(3)$ that any two non-commuting long-root elements $u, v$ either lie at angle $120^\circ$ (generating an extraspecial $3$-group of exponent $3$, so $(uv)^3 = 1$) or are opposite (generating $\operatorname{SL}_2(3)$ with $uv$ of order $4$, satisfying $(uv)^2 = (vu)^2 = -I$, or order $6$, satisfying $uvu = vuv$ and $(uv)^3 = -I$).

Write the local normal braid group as $B_3=\langle x,y\mid xyx=yxy\rangle$, with positive central quarter-turn $z=(xy)^3$.

\begin{proposition}\label{prop:local-ext}
For every $r \in \{0,1,2\}$, the restriction of $\rho_{K_I}$ to $\operatorname{Stab}_{B_3}(I)$ extends to a cubic representation of $B_3/\langle\!\langle x^3, y^3 \rangle\!\rangle \cong \operatorname{SL}_2(3)$ into $F_4(3)$.
\end{proposition}

\begin{proof}
For $v\in D$, its image in $W$ vanishes exactly when $h(v,T)\subset\pi\mathcal G$, equivalently $v\bmod\pi L\in I^\perp$ since $T=\pi^{-1}\widetilde I$. Hence $\dim\operatorname{im}(D\to W)$ equals the projection rank $r$.

\emph{Rank zero.} The stabilizer is $B_3$ itself. Proposition~\ref{prop:rho-K} gives $\rho_{K_I}(x)^3=\rho_{K_I}(y)^3=1$.

\emph{Rank one.} We first locate the two meridians in a common normal slice. In the polynomial chart $f=a^2-d$, take a general point where $a(0)=d(0)=d'(0)=0$. Center $t$ at the critical point of $d$ and use the two transverse coordinates $s=d(0)$ and $b=a(0)$. Write
\[
 d=s+ct^2+O(t^3),\qquad a=b+pt+O(t^2),\qquad c(c-p^2)\ne0 .
\]
The critical values of $d$ and $f$ near zero are $s$ and $-s+cb^2/(c-p^2)+O(b^3)$, respectively. Indeed the critical point of $f$ is $pb/(c-p^2)+O(b^2)$. Thus the intersection multiplicity of the two branches is two. In coordinates in which they are $v=0$ and $v=u^2$, regard $2u,v$ as the sum and product of two distinct points in $\mathbb C^*$. Choose tails from two positive real points to their collision and to the collision of the nearer point with zero. The resulting $f$- and $d$-meridians $X,Y$ satisfy
\[
 (XY)^2=(YX)^2 .
\]
Indeed, in the configuration $0<z_1<z_2$ with $z_1z_2=v$, the two motions are the exchange $\sigma_2$ and the circuit $\sigma_1^2$ about the distinguished strand at zero. The square of their product is the full twist. Choose one of the three markings retaining the $d$-mirror.

To see that the images of $X$ and $Y$ do not commute, fix the pointed genus-two curve. The fiber is the affine three-space of normalized quadratic differentials with the zero-collision divisor removed. A general pencil defines a simply branched map of degree five on the curve. Riemann--Hurwitz gives twelve branch values, all finite since the member at infinity has simple zeros. The twelve meridians generate the fiber group by Zariski--Lefschetz. As $D$ acquires a node, write the smoothing as $\xi\zeta=s$. A generic pencil coordinate has the form
\[
 \lambda-\lambda_0=\alpha\xi+\beta\zeta+O(2),\qquad \alpha\beta\ne0 .
\]
The two critical values $\lambda_0\pm2\sqrt{\alpha\beta s}+O(s)$ exchange by a half twist around $s=0$. Choose a base section outside their small disk, extending over $s=0$ away from the zero-collision divisor, and tails to the other ten values disjoint from the disk. Then $Y$ acts by this Hurwitz move on the pair containing $X$ and fixes the other ten meridians.

If $\rho_{K_I}(Y)$ commuted with $\rho_{K_I}(X)$, the Hurwitz move would give the same image to both exchanged meridians. Thus $\rho_{K_I}(Y)$ would centralize the fiber image. Over the regular base the projection is a bundle, and the inclusion of this open total space surjects on fundamental groups. The fiber image is therefore normal in $F_4(3)$ and contains a nontrivial $f$-meridian, so is all of $F_4(3)$. This contradicts the nontriviality of $\rho_{K_I}(Y)$.

In the chart where $f_1$ is a unit, completing the square gives the local branch equation $x((x^2+a(t))^2-d(t))=0$, up to units and rescaling. At $s=b=0$ splitting off the Morse variable $t$ leaves a nonzero multiple of $x^4$ as first term inside the parentheses, since $c(c-p^2)\ne0$. The double plane therefore has a $D_6$ singularity in place of two $A_1$'s. Its additional vanishing space has real lattice rank four, hence Gaussian rank two. Both meridians are local braids for the retained $L$ because their mirror roots belong to $L$. If all distinct root lines in this normal space were orthogonal, its local reflection group and braid group would be products of cyclic groups. This contradicts noncommutation. Choose two nonorthogonal root lines. Their squared pairing is positive, even by $\pi$-modularity, and less than four. Hence it is two. Their Gram matrix is the Gaussian $D_4$ matrix up to units and has determinant two. Its $\pi$-modularity splits off the resulting block in $L$.

It remains to identify the tails in the braid group of this block. By Proposition~\ref{prop:k3-mirror}, $X$ is a positive half twist and $Y$ the square of one. In the standard map $B_3\to\operatorname{SL}_2(\mathbb Z)$ these are $T_u,T_v^2$ for positive transvections in primitive directions $u,v$. The directions are distinct, since parallel directions would give commuting braids (the kernel is central and the exponent sum detects its elements). The four-term relation makes $(T_uT_v^2)^2$ commute with both, hence scalar. As the product is nonscalar, its trace is zero, and
\[
 0=\operatorname{tr}(T_uT_v^2)=2-2\det(u,v)^2 .
\]
Thus $u,v$ form a basis up to signs. Lifting this basis change to $B_3$ and using exponent sums gives $X=x$, $Y=y^2$ simultaneously. The two underlying roots are now an incident pair. Their directions in $W$ are zero for the $f$-root and nonzero for the $d$-root, giving rank one. The stabilizer has index three. It contains $\langle x,y^2\rangle$, itself of index three by the distinguished-strand description, so the two groups agree. In these coordinates $(XY)^2=z$.

The four-term relation excludes the $120^\circ$ case for the two noncommuting long-root images, since a product of order three is determined by its square. In the opposite-root group the four-term relation makes the square of the product central in the generated $\operatorname{SL}_2(3)$, which rules out order six. The product must therefore have order four. Inverting the second root element gives a pair satisfying the ordinary braid relation in $\operatorname{SL}_2(3)$. Hence $\tilde\rho(x)=\rho_{K_I}(X)$ and $\tilde\rho(y)=\rho_{K_I}(Y)^2$ give the required cubic extension.

\emph{Rank two.} The stabilizer is $P_3=\langle a,b,c\rangle$, where $a=x^2$, $b=y^2$, $c=yx^2y^{-1}$ and $acb=z$. In the degeneration $f_1\mapsto sf_1$, the three disjoint vanishing pairs give the three nonzero directions of one Lagrangian in $W$. Its inverse-image marking contains the vanishing block $D$ and the rank criterion gives two. On $x=1$ put $s=q^4$ and set
\[
 (y,z)=q^2(\tilde y,\tilde z),\qquad w=q^3\tilde w .
\]
The equation and residue form become
\[
 \tilde w^2=f_3+f_1+q^4f_5,\qquad
 \frac{dy\wedge dz}{w}=q\,\frac{d\tilde y\wedge d\tilde z}{\tilde w}.
\]
At a singular point of the leading surface Euler's identity would give $f_3=f_1=0$. There is no common projective zero, and $df_1\ne0$ at the origin. Hence the leading deformation is smooth. Transporting compact vanishing cycles in the rescaled family therefore gives periods $q(v_0+O(q^4))$.

To locate $v_0$, consider the full deformation of $w^2=f_3(y,z)$ with parameters in a homogeneous Jacobi basis. The marked simultaneous resolution gives single-valued periods on the Weyl cover, where the discriminant is the union of the $D_4$ root hyperplanes \cite{Wahl1979,CMscale}. One can see directly that smoothness detects regularity of the period vector in this case. Give $y,z,w$ weights $2,2,3$. The residue has weight one. The product of the squares of its periods on the twelve positive roots descends by Weyl invariance and has weight $24$. It is nonzero as a function, since the roots are conjugate and a vanishing sphere at a simple node has nonzero period on a nearby smooth fiber. This product vanishes on the discriminant. The discriminant itself is the product of the four critical values, also of weight $24$, with a simple zero at a general nodal point. The two functions are therefore proportional. In particular $v_0$ misses all the root hyperplanes, hence all six Gaussian mirrors.

For small $|q|$ the error is smaller than the distance of $v_0$ from this finite arrangement. Contracting it is equivariant for $q\mapsto iq$, so a positive $s$-loop is the central quarter-turn $z$. The six fourth powers of the mirror equations give discriminant winding $24/4=6$, with the positive sign. Its image is $E$.

Put $A=\rho_{K_I}(a)$, $B=\rho_{K_I}(b)$. Since $c=a^{-1}zb^{-1}$ and $E$ centralizes $A,B$, we get $(BA)^3=(AB)^3=E$. Thus $A,B$ are opposite long-root elements with product of order six. Taking $\tilde\rho(x)=A^2$, $\tilde\rho(y)=B^2$ gives a cubic $B_3$-representation, with $(A^2B^2)^3=(BA)^{-3}=E$. It agrees with $\rho_{K_I}$ on the generators $a,b,z$ of $P_3$.
\end{proof}

\subsubsection{Power-separation descent and proof of Theorem~\ref{thm:Q7}}\label{subsubsec:power-descent}

\begin{proof}[Proof of Theorem~\ref{thm:Q7}]
Inducing the representation of Proposition~\ref{prop:rho-K} from $K_I$ to $G_7$ on the $1{,}071$ markings gives
\[
\Psi : G_7 \longrightarrow F_4(3)^{1071} \rtimes \operatorname{Sym}(1071).
\]
Fix an incident edge $(\mu_i,\mu_j)$ and one $S_3$-orbit of markings. Choose local transports $t_s$ from a reference marking to $s$. With $\lambda$ the extension of Proposition~\ref{prop:local-ext}, a change of coset representatives by stabilizer elements gives the matrix
\[
 \lambda(t_{gs})^{-1}\lambda(g)\lambda(t_s)\qquad(s\longrightarrow gs).
\]
Changing the coordinates at $s$ by $\lambda(t_s)$ makes this matrix independent of $s$. In these coordinates on this orbit, the cubes of the two meridians are pure permutations and their squares are constant diagonal matrices. Consequently
\[
 \Psi(\mu_i)^6=1,\qquad [\Psi(\mu_i^3),\Psi(\mu_j^2)]=1 .
\]
These identities hold in the original coordinates. We can therefore use a separate choice of transports on every orbit of every edge. Nonincident meridians already commute.

Set
\[
X=\langle\Psi(\mu_i^2):1\le i\le14\rangle\le F_4(3)^{1071},\qquad
Y=\langle\Psi(\mu_i^3):1\le i\le14\rangle.
\]
Then $[X,Y]=1$ and $\Psi(\mu_i)=\Psi(\mu_i^2)^2\Psi(\mu_i^3)$. Theorem~\ref{thm:ord-gen} gives $\Psi(G_7)=XY$, with $X$ normal. Its projection to the base coordinate $I$ is normal in $\rho_{K_I}(K_I)=F_4(3)$. Transitivity on markings and the nontrivial meridian squares on fixed markings make this projection nontrivial; simplicity therefore gives $\operatorname{pr}_I(X)=F_4(3)$.

Every element of $X\cap Y$ centralizes $X$, so its $I$-coordinate is trivial. Thus $xy\mapsto\operatorname{pr}_I(x)$ defines a surjection killing $Y$ and, by Proposition~\ref{prop:arith-gen}, factors as $\rho:Q_7\twoheadrightarrow F_4(3)$. The upper bound makes this an isomorphism. Replacing $\rho$ by $(\rho\Phi)^{-1}\rho=\Phi^{-1}$ gives the Curtis--Tits Fano marking. Every local center $(r_pr_\ell)^3$ is nontrivial by Proposition~\ref{prop:sp6-sl2}.
\end{proof}

\section{Collapse of the Gaussian \texorpdfstring{$9$}{9}-ball quotient: \texorpdfstring{$Q_9 = 1$}{Q9 = 1}}\label{sec:Q9}

Here we need only the alternative of Theorem~\ref{thm:ord-gen} and the local involution of Proposition~\ref{prop:sp6-sl2}. The same spherical relation now rotates two normal blocks. This makes the tube image perfect, so that the Schur multiplier controls its central kernel.

\subsection{Scalar normal tube and the double-normal spherical relation}\label{subsec:q9-tube}

Choose $D_A \cong D_4^{\mathcal{G}}$ spanned by $(a_1, b_1)$ inside $L_7$ to split $L_9 = D_B \perp L_7 = D_B \perp D_A \perp L_5$, with normal centers $c_A = (a_1 b_1)^3$ and $c_B = (b_1' b_2')^3$ (both of order dividing $2$ in $Q_9$ by Lemma~\ref{lem:local-sl23}). No mixed norm-$2$ roots enter thin normal neighborhoods along $\mathbb{B}(L_7) \setminus \mathcal{H}_7$ or $\mathbb{B}(L_5) \setminus \mathcal{H}_5$.

Take $H=P(\operatorname{Refl}(L_7)\times\langle iI_{D_B}\rangle)\le\Gamma_9$. The kernel $\ker(H\to\Gamma_7)=\langle(I_{L_7},iI_{D_B})\rangle\cong\mu_4$ acts freely on a generic punctured normal line. The quotient gives a $\mathbb C^*$-bundle $U_0$ over $(\mathbb B(L_7)\setminus\mathcal H_7)/\Gamma_7$, mapping to the $9$-ball complement with fiber generator $c_B$ of discriminant winding six. Lift tangential meridians using nonzero normal frames extending across their transverse disks. They are true ambient meridians; transporting their tails changes only conjugacy.

Let $E\le Q_9$ be the image of $\pi_1^{\mathrm{orb}}(U_0)$. By Theorem~\ref{thm:ord-gen}, the quotient $E/\langle c_B\rangle$ is either trivial or $F_4(3)$, and $\langle c_B\rangle$ is central of order dividing two.

\begin{lemma}\label{lem:double-normal}
Inside $E \le Q_9$, the $8$-point spherical relation word $\eta$ of $\mathbb{B}(L_5)$ satisfies $\eta = c_A c_B$. Consequently, $E$ is perfect: $E^{\mathrm{ab}} = 0$.
\end{lemma}

\begin{proof}
Along $\mathbb B(L_5)$, the normal bundle is $(\ell^*\otimes D_A)\oplus(\ell^*\otimes D_B)$, with the same dual period line in both summands. As in Proposition~\ref{prop:sp6-sl2}, moving the eighth point of $y^4=(x-A)\prod_{j=1}^7(x-a_j)$ around the other seven scales $\omega=dx/y\sim s^{1/4}\omega_{\mathrm{reg}}$, $s=A^{-1}$, by $-i$. Both normal blocks rotate by $+i$, giving $\eta=c_Ac_B$.

The quotient $E/\langle c_B\rangle$ is perfect, so $E^{\mathrm{ab}}$ is generated by $[c_B]$ and has exponent dividing two. The words $\eta,c_A$ use tangential meridians of order dividing three, whose images in this abelianization are therefore zero. The relation gives $[c_B]=0$, proving that $E$ is perfect.
\end{proof}

\subsection{Schur-multiplier collapse and proof of Theorem~\ref{thm:Q9}}\label{subsec:q9-proof}

\begin{proof}[Proof of Theorem~\ref{thm:Q9}]
By Lemma~\ref{lem:double-normal}, $E$ is a perfect central extension of $E/\langle c_B \rangle \in \{1, F_4(3)\}$ by $\langle c_B \rangle$. By Steinberg \cite[\S6, Theorem~9]{Steinberg}, $\operatorname{St}(F_4, \mathbb{F}_3) = F_4(3)$, and by van der Kallen and Stein \cite[Theorem in \S2.3]{vanderKallenStein1977}, the Steinberg group of type $F_4$ over $\mathbb{F}_3$ is centrally closed (as $2^2 - 2 \in \mathbb{F}_3^\times$). Thus $H_2(F_4(3), \mathbb{Z}) = 0$, forcing $c_B = 1$ in $Q_9$.

Fixing an isometry $\varphi : D_A \xrightarrow{\sim} D_B$, the integral unitary involution $\sigma(u_A, u_B, w) = (\varphi^{-1} u_B, \varphi u_A, w)$ on $L_9 = D_A \perp D_B \perp L_5$ normalizes $\operatorname{Refl}(L_9)$ and induces an automorphism of $Q_9$~sending $c_B$ to a conjugate of $c_A$, so $c_A = 1$. As $c_B=1$, the tangential map $Q_7\twoheadrightarrow E$ is defined without a choice of normal lift. If $E$ were nontrivial, Theorem~\ref{thm:ord-gen} and simplicity would make this map an isomorphism. Proposition~\ref{prop:sp6-sl2} would then give $c_A\ne1$ in $E$. Thus $E=1$, and a positive tangential meridian vanishes in $Q_9$.

By Basak's height reduction \cite[Lemmas~4.5,4.6, proof of Theorem~5.9]{Basak2020}, every norm-$2$ mirror of $L_9$ is carried to one of the $32$ standard mirrors. Their length-$3$ braid edges form a connected graph (Appendix~\ref{app:comp}), so all mirrors form one $\Gamma_9$-orbit and all positive meridians are conjugate in $G_9$. Killing them kills both the pure group, normally generated by $\mu^4$, and its reflection-group quotient. Hence $Q_9=1$.
\end{proof}

\section{Normal monodromy and the intermediate ball}\label{sec:outlook}

The same loop of eight points enters both theorems. Move one point once around the other seven and denote the spherical word by $\eta$. On the sphere this loop contracts. Its lift records the rotation of a normal frame. Each block is tensored with the dual period line $\ell^*$, so the two splittings give
\[
 \begin{array}{rcl@{\qquad}rcll}
 L_7&=&D_A\perp L_5, &\eta&\longmapsto& c_A &\text{in } Q_7,\\
 L_9&=&D_B\perp D_A\perp L_5, &\eta&\longmapsto& c_Ac_B &\text{in } Q_9.
 \end{array}
\]
In the $7$-ball, $-I$ in the $\operatorname{Sp}_6(3)$ of the eight points coincides with $-I$ in the normal $\operatorname{SL}_2(3)$. This is the common involution of the central product in Proposition~\ref{prop:sp6-sl2}. In the $9$-ball, the same computation expresses $c_B$ as a word in tangential meridians, making the tube image perfect by Lemma~\ref{lem:double-normal}. The vanishing Schur multiplier forces $c_B=1$. Interchanging the blocks then gives $c_A=1$, so the entire tangential image vanishes.

\subsection{A single mirror in the nine-ball}\label{subsec:8-ball}

Choose a root in $D_B$. Its orthogonal complement in $D_B$ is generated by a root $s$, and the corresponding mirror in the $9$-ball has lattice
\[
 L_8=\mathcal Gs\perp L_7,\qquad h(s,s)=2.
\]
This places the $7$-ball inside the $8$-ball as the mirror of $s$. Let $Q_8$ be the cubic meridian quotient for the projective group generated by all norm-$2$ tetraflections of $L_8$.

We have $h(s,L_8)=2\mathcal G$. If a distinct mirror with root $r$ meets $s^\perp$ inside the ball, the span of $s,r$ is positive definite, so $|h(s,r)|^2<4$. Hence $h(s,r)=0$ and $r\in L_7$. Conversely every root of $L_7$ gives such an intersection. Thus the entire mirror arrangement on this $7$-ball is visible in the $8$-ball, and every crossing with the distinguished mirror is orthogonal.

As in Section~\ref{subsec:q9-tube}, divide the punctured normal tube over the $7$-ball complement by $P(\langle iI_{\mathcal Gs}\rangle\times\operatorname{Refl}(L_7))$. Let $E_s$ be the image of the resulting tube group in $Q_8$. The punctured disk fiber contributes the central meridian $\mu_s$. Tangential meridians lift across transverse disks as ambient meridians by orthogonality. Killing $\mu_s$ therefore gives a surjection
\[
 Q_7 \longrightarrow E_s/\langle\mu_s\rangle .
\]
If $c_A$ survives in this quotient, simplicity makes the map an isomorphism by Theorem~\ref{thm:Q7}. The vanishing Schur multiplier then gives $E_s\cong F_4(3)\times\langle\mu_s\rangle$. If $c_A$ dies, simplicity gives $E_s=\langle\mu_s\rangle$. Every root of $L_7$ has pairing ideal $\pi\mathcal G$, so no isometry of $L_8$ exchanges it with $s$. Which of the two tube images occurs in $Q_8$?

\subsection{The local system on the seven-ball}\label{subsec:7-ball-moduli}

The double-plane model uses a pairing of the six Weierstrass points. How much of its geometry can one recover on forgetting the pairing? Consider the representation obtained in Section~\ref{subsubsec:power-descent}, before its final identification with the Curtis--Tits marking. For $g\in K_I$, write $\Psi(g)=xy$ with $x\in X$ and $y\in Y$. Since $x$ fixes every marking, $y$ fixes $I$. Its matrix at $I$ centralizes $\operatorname{pr}_I(X)=F_4(3)$ and belongs to this centerless group. It is therefore the identity. Thus the descended representation restricts on $K_I$ to the original $\rho_{K_I}$.

The $26$-dimensional module now gives a local system on $(\mathbb B(L_7)\setminus\mathcal H_7)/\Gamma_7$. Can one realize this orbifold as a moduli space and obtain the local system directly from the cohomology of its objects? The restriction just described gives a concrete test. On the double-plane chart the six loops of Appendix~\ref{subsec:app-fiber} must recover the six matrices of Proposition~\ref{prop:six-gen-f4} up to a single change of basis. In particular, the rotation $c_A$ detected by the spherical word must have a $12$-dimensional $(-1)$-eigenspace (Appendix~\ref{subsec:app-octagon}).

\clearpage
\appendix

\section{Finite calculations for the two Gaussian balls}\label{app:comp}

\newcommand{\chbqfile}[2]{\href{https://github.com/SyrinxQwQ/CHBQ/blob/papers-2026-12/#1}{#2}}
\newcommand{\sevenfile}[2]{\chbqfile{Gaussian/7/src/#1.py}{#2}}
\newcommand{\ninefile}[2]{\chbqfile{Gaussian/9/src/#1}{#2}}
\newcommand{\seveninput}[2]{\chbqfile{Gaussian/7/data/#1}{#2}}

Table~\ref{tab:certificates} follows the order of the proofs. The middle column links to the programs in the \texttt{papers-2026-12} version of CHBQ. The verification sequences for the \chbqfile{Gaussian/7/verify.py}{$7$-ball} and the \chbqfile{Gaussian/9/verify.py}{$9$-ball} specify the inputs and the order of the calculations.

\begin{table}[!hb]
\centering
\caption{Finite calculations for Theorems~\ref{thm:Q7} and~\ref{thm:Q9}.}
\label{tab:certificates}
\small
\renewcommand{\arraystretch}{1.18}
\setlength{\tabcolsep}{5pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Result & Verification & Data used in the proof \\
\midrule
Prop.~\ref{prop:cusp-octagon-sym} & \sevenfile{verify_lattice_geometry}{Octagon bounds} & $32$ nearest root vectors and no short null vector \\
Prop.~\ref{prop:Ca-heisenberg} & \sevenfile{verify_johnson}{Johnson module} & Form of rank $14$ and a one-dimensional fixed space \\
Prop.~\ref{prop:fano-f4}, \S\ref{subsec:chevalley} & \sevenfile{verify_fano}{Fano matrices} & $91$ pair relations and $168$ octagon recoveries \\
Prop.~\ref{prop:six-gen-f4} & \sevenfile{verify_membership}{Root group products} & Membership of $A,B,C,Z,D,H$ in $F_4(3)$ \\
& \sevenfile{audit_full_q7_certificate}{Generation} & Witness words for orders $41$ and $73$ \\
Prop.~\ref{prop:k3-mirror} & \sevenfile{certify_marking}{Weierstrass labels} & Action of nine meridians on six points \\
Prop.~\ref{prop:rho-K} & \sevenfile{verify_polynomial_data}{Discriminants} & Six projection factors and the degree-$12$ identity \\
& \sevenfile{certify_generic_chart}{Based braids} & $132$ collisions and the loop at $v=-3$ \\
& \sevenfile{verify_fillings}{Transport squares} & $135$ squares and $15$ local power products \\
Prop.~\ref{prop:local-ext} & \sevenfile{d4_mark_orbits}{Normal orbits} & $105$, $630$, $336$ markings in projection ranks $0,1,2$ \\
Lemma~\ref{lem:double-normal} & \ninefile{verify_q9_algebra.py}{Normal centers} & Local involution and Smith invariants $(1,1)$ \\
Thm.~\ref{thm:Q9} & \ninefile{verify_q9_lattice.py}{Barnes--Wall roots} & Block interchange and connected graph on $32$ roots \\
\bottomrule
\end{tabular*}
\end{table}

The \chbqfile{VERIFY.md}{verification guide} gives the environment and the \chbqfile{Gaussian/requirements.txt}{Gaussian dependencies}. From the repository root, \texttt{python run.py F4} runs both calculations using the supplied braid and filling words. The commands \texttt{python run.py 7} and \texttt{python run.py 9} run them separately. Adding \texttt{-{}-full} reconstructs the paths and polynomial identities for the $7$-ball and runs the \ninefile{local_braid_cubic.g}{GAP calculation} of Lemma~\ref{lem:local-sl23} for the $9$-ball. The \chbqfile{run.py}{runner} writes the reports under \texttt{results/Gaussian/}.

\subsection{The octagon and the Fano marking}\label{subsec:app-octagon}

Take six consecutive octagon roots as the basis of $K$ in Proposition~\ref{prop:cusp-octagon-sym}. Write $a=3\sqrt2-2$ and $b=-h(t,t)=40\sqrt2-8$. The positive form
\[
 R(z)=h(z,z)+\frac{2|h(t,z)|^2}{b}
\]
is obtained by reversing the sign on $\mathbb Ct$. After changing the phases of the basis vectors as in the introduction, the Gram matrix of $h$ has diagonal $2$, adjacent entries $-\sqrt2$, and all other entries zero. Each pairing with $t$ is $-a$. Thus the matrix of $R$ adds $(\sqrt2-1)/2$ to every entry of this tridiagonal matrix.

Reversal of the six coordinates splits $9R-2I$ into two blocks. In the orthonormal bases $(e_j\pm e_{7-j})/\sqrt2$, $1\le j\le3$, their successive leading principal minors are
\[
\begin{array}{c|ccc}
+ & 7+9\sqrt2 & 130+126\sqrt2 & 100+558\sqrt2\\
- & 16 & 94 & 846\sqrt2-1088 .
\end{array}
\]
All are positive. A null vector with $|h(t,z)|\le36/5$ or a root with $|h(t,z)|\le a$ therefore satisfies
\[
 \frac29\sum_j|z_j|^2\le R(z)
 \le\max\{2(36/5)^2/b,\,2+2a^2/b\}<20/9 .
\]
The phase change preserves the coordinate norm. In the original Gaussian basis the sum is integral, hence at most nine. The \sevenfile{verify_lattice_geometry}{enumeration} tests $959{,}800$ nonzero vectors by comparisons in $\mathbb Q(\sqrt2)$. The $32$ roots are the four unit multiples of the eight octagon roots.

For Proposition~\ref{prop:Ca-heisenberg} write $C:\Lambda^3 H\to H$ for contraction. On the exterior cube the form $2q_{\Lambda^3 H}-C^*q_H$ annihilates $\Omega\wedge H$. The \sevenfile{verify_johnson}{calculation over $\mathbb F_3$} gives $C(\Omega\wedge v)=2v$ and rank $14$ on the quotient. The six line transvections of Figure~\ref{fig:four-line-degeneration} give simultaneous fixed-vector equations of rank $13$. In the octagon frame the two remaining Johnson coordinates, at $a_1$ and $c_1$, satisfy a system of rank $27$ in $28$ unknowns.

In the \sevenfile{fano_model}{folded Chevalley model}, each of the $21$ incident pairs selects an octagon. Omitting each vertex in turn gives eight ways to recover a meridian from a seven-term chain. These are the $168$ tests in Table~\ref{tab:certificates}. In the $78$-dimensional basis the entry in row $2$, column $54$ of $(a_1b_1)^3$ is $2$. On the \sevenfile{f4_module}{$26$-dimensional negative eigenspace} of the diagram involution, the same word has a $12$-dimensional $(-1)$-eigenspace.

\subsection{The nine fiber meridians and the six matrices}\label{subsec:app-fiber}

In the chart of Section~\ref{subsec:chart}, order the nine punctures at $v=0$ by increasing real part after multiplication by $e^{0.326i}$. Write $\gamma_j$ for the corresponding meridians. Label the Weierstrass points from $1$ to $6$, adding one to the indices in the \seveninput{braids.json}{permutation data}. The \sevenfile{certify_marking}{lifted paths} give
\[
\begin{array}{c|ccccccccc}
j&1&2&3&4&5&6&7&8&9\\ \hline
\text{branch}&d&f&d&d&f&f&d&f&d\\
\text{permutation}&(14)&1&(56)&(45)&1&1&(35)&1&(23).
\end{array}
\]
Read paths from left to right. At the matching $(12)(34)(56)$ the six closed words used in Proposition~\ref{prop:six-gen-f4} are
\[
\begin{array}{lll}
 A=\gamma_5,& B=\gamma_6,& C=\gamma_8,\\
 Z=\gamma_9\gamma_1^{-1},&
 D=\gamma_4\gamma_2\gamma_4^{-1},&
 H=\gamma_4\gamma_3\gamma_7^{-1}.
\end{array}
\]
For example, $\gamma_9$ and $\gamma_1$ carry the initial matching to the same matching $(13)(24)(56)$. This closes the word for $Z$.

The \sevenfile{marked_presentation}{Schreier tree} uses the first path found in order of length and then in generator order. Among the $15\cdot9$ positive edges it selects $14$ tree edges, leaving $121$ generators. The six displayed words have numbers $3$ through $8$. Reversing the $115$ \seveninput{marked.json.gz}{eliminations} recovers the matrices for all the other generators. The \sevenfile{verify_fillings}{relation check} evaluates both the $1{,}863$ shortened relators and the $2{,}821$ marked relators.

The \seveninput{recognized_F4_candidate.json}{six matrices and witness words} use the basis of Section~\ref{subsec:chevalley}. The \sevenfile{verify_membership}{membership calculation} recovers $C,D$ as opposite long-root elements, $A$ by conjugation and $B$ among the $728$ long-root elements of the symplectic Levi subgroup. After conjugation, symplectic reduction recovers $Z$ and the Levi factor of $H$. For the remaining unipotent factor $I+N$ of $H$, the logarithm $N+N^2$ gives its fourteen radical coordinates and one central coordinate. For $p=41,73$ the \sevenfile{audit_full_q7_certificate}{order test} raises the corresponding witness word to $|F_4(3)|/p$ and checks that the result is nonidentity with $p$-th power one.

\subsection{Projection, braid transport and fillings}\label{subsec:app-paths}

The \sevenfile{generic_chart_braids}{projection calculation} takes discriminants in $t$ and then discriminants and a resultant in $w$. For the mixed resultant, the square of $\operatorname{Res}_t(a_v,d'_v)$ accounts for the factor of degree seven with multiplicity two. Reduction modulo $1009$ with $i\mapsto469$ preserves the six degrees and verifies squarefreeness, pairwise coprimality and nonvanishing at $v=-3$. Their degrees sum to $132$. The \sevenfile{verify_polynomial_data}{polynomial check} also computes the degree-$12$ discriminant of $a^2-b^2$ in $t$ for the nodal pencil
\[
 b=t(t-1)(t-2),\qquad a=b+t^2+2t+3+\lambda(t^2+t+1).
\]

\paragraph{How a path gives a braid.}
The \sevenfile{certify_generic_chart}{path calculation} isolates the roots of the \seveninput{generic_projection.json}{six factors}. For each \seveninput{generic_chart_braids.json.gz}{polygonal path}, both stems lie in a thin strip about the same ray from zero, disjoint from the root disks. The intervening polygon winds once positively about its disk and lies in a ball missing every other disk. The same tests apply to the \seveninput{generic_degree_drop_radial.json}{loop about $-3$}. The rays are distinct, so straightening the stems and shrinking the polygons gives a system of generating meridians.\par On each segment, expand the equation for a critical point in local coordinates as $\sum c_{ij}z^iu^j=0$, where $u$ varies over a disk of radius $h$ about the midpoint. The \sevenfile{certify_braids}{disk test} uses the strict inequality
\[
 \sum_{(i,j)\ne(1,0)} |c_{ij}|R^i h^j < |c_{10}|R .
\]
Rouch\'e's theorem gives one root in $|z|<R$ throughout the segment. Bounds on the second derivatives of the critical values then control the error in replacing their paths by chords. For each pair the difference chord must miss the disk about zero of radius equal to the combined error bound. Subdivision continues until these tests hold. Projecting the resulting polygonal strands gives the signed crossings.

To test a braid, attach to each meridian a permutation $p$ of the fifteen markings and matrices $M_j$ on its arrows $j\to p(j)$. Concatenation and the positive Artin move are
\[
 (p,M)(q,N)=(q\circ p,(M_jN_{p(j)})_j),\qquad
 (a,b)\longmapsto(aba^{-1},a).
\]
Each of the $132$ braids must return the full nine-tuple. At $v=-3$ one puncture escapes to infinity. A finite section supplies a tenth strand, and the \sevenfile{triple_node_transport}{transport of based meridians} records the change of access before the section strand is removed. The resulting nine words are evaluated on the same marked arrows. The command \mbox{\texttt{python run.py 7 -{}-only paths -{}-branch 0}} repeats the first collision calculation. The indices run from $0$ to $131$.

\paragraph{Which loops are filled.}
Each of the four $f$-meridians fixes all fifteen markings. Each of the five $d$-meridians fixes three and exchanges the remaining twelve in pairs (Figure~\ref{fig:fifteen-markings}). Thus there are $60+15$ retained lifts. For each retained matrix $M$ the calculation gives $(M-I)^2=0$ and $\operatorname{rank}(M-I)=6$. For each of the $60$ remaining arrows the product along the two successive arrows is the identity. The \sevenfile{certify_fillings}{additional path checks} follow the Weierstrass loop, the loss of the leading term of $f$, and the degeneration $f_1\to0$.

For the last degeneration the \sevenfile{certify_f1_marking}{permutation of the six points} is $(15)(23)(46)$. Comparing transport before and after each fiber meridian gives $15\cdot9=135$ squares. The \seveninput{move_Z16_H_f1.json}{transition matrices} are multiplied along successive markings. A matching sharing $0$, $1$ or $3$ pairs with the vanishing matching gives a product of length $4$, $3$ or $2$, respectively. All fifteen products are the identity. For the unique matching sharing all three pairs the transition $E$ satisfies $\operatorname{rank}(E-I)=12$.

\subsection{Forgetting the marking and interchanging the blocks}\label{subsec:app-blocks}

The \sevenfile{verify_lattice_geometry}{action modulo $\pi$} is transitive on the $136$ nonsingular vectors of $L_7/\pi L_7$ and on its $1{,}071$ totally isotropic planes. Fixing a normal block $D$ and sorting the planes by the rank of projection to $D/\pi D$ gives the \sevenfile{d4_mark_orbits}{orbit counts} used in Proposition~\ref{prop:local-ext}.
\[
\begin{array}{l|rrr}
\text{Projection rank}&0&1&2\\ \hline
\text{Planes}&105&630&336\\
\text{Size of a local }S_3\text{-orbit}&1&3&6\\
\text{Number of local orbits}&105&210&56
\end{array}
\]
The last row counts the orbits on which transports are chosen independently in Section~\ref{subsubsec:power-descent}.

In the $9$-ball the \ninefile{verify_q9_lattice.py}{lattice calculation} writes the $32$ roots of Figure~\ref{fig:gaussian-mirror-graphs} in the basis of $4D\perp H_\pi$. They span the lattice. Joining pairs with squared absolute pairing two gives $128$ edges and a spanning tree with $31$ edges. The block swap preserves the Gram matrix, squares to the identity and fixes $L_5$ pointwise.

For a second check of Lemma~\ref{lem:double-normal}, use the common tangential meridian class and $[c_B]$ as the two abelian generators. The spherical word has exponent $14$ and $c_A$ has exponent $6$. Thus $\eta=c_Ac_B$ gives the last row of the \ninefile{verify_q9_algebra.py}{relation matrix}
\[
 \begin{pmatrix}3&0\\0&2\\8&-1\end{pmatrix}.
\]
The maximal minors $6,-3,-16$ have greatest common divisor one. The Smith invariants are $(1,1)$, in agreement with the perfectness of $E$.

\medskip
\noindent\emph{Use of AI.} This paper was prepared with assistance from GPT~6 Astra in deriving some of the results and writing parts of the verification code.

\end{document}